\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-fifth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Hil}{\mathcal H}
\newcommand{\calR}{\mathcal R}
\newcommand{\calK}{\mathcal K}
\newcommand{\calL}{\mathcal L}
\newcommand{\calD}{\mathcal D}
\newcommand{\calE}{\mathcal E}
\newcommand{\calB}{\mathcal B}
\newcommand{\bg}{\bar g}
\newcommand{\bh}{\bar h}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\mylink}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={CGI 65 — Two Rank Thresholds in Singular-Value Asymptotics for Resolvent Commutators}}
\title[CGI 65 --- Rank thresholds for resolvent commutators]{CGI 65 --- Two Rank Thresholds in Singular-Value\\ Asymptotics for Resolvent Commutators}
\begin{document}
\begin{abstract}
Let \(A,B\) be positive semidefinite matrices and \(X\) a
contraction. Put \(D=AX-XB\) and \(Y_z=(I+zA)^{-1}D(I+zB)^{-1}\).
With \(s_{k+1}(D)=1\), we take the supremum of \(s_{k+m}(Y_z)\) over all finite
dimensions. For \(z=t>0\) and \(m\le k<2m\), the first loss from
one is \(3t^{4/3}/\sqrt[3]2\). The coefficient of \(t^2\) equals
\(3\) for \(k/m<3/2\) and \(3.455943225316\ldots\) for
\(3/2\le k/m<5/3\). For \(5/3\le k/m<2\), the normalized remainder has
lower limit at least \(3.46492951509\) and upper limit
at most \(3.47257719\).
The estimates extend uniformly to complex parameters
with \(|z|^2/\Rea z\to0\) in the open right half-plane. A
rank obstruction on a space of dimension \(2m-k\) gives the
upper bounds. A family of six-by-six matrices attains the
second coefficient asymptotically. Both arguments use the same
isolated algebraic point. A ten-by-nine family proves the
second strict increase.
\end{abstract}
\maketitle

\section{Increasing the rank bound by five}

Consider the matrices \(D\) and \(Y_t\) in the abstract, with \(t>0\).
For a matrix \(T\), the best approximation of rank at most \(r\) has
spectral norm error
\[
 e_r(T)=\min_{\rank F\le r}\norm{T-F}=s_{r+1}(T).
\]
Truncating a singular value decomposition attains this error.
For the reverse inequality, the kernel of \(F\) meets the span of the
first \(r+1\) right singular vectors in a nonzero vector whenever
\(r<\rank T\).

Normalize \(e_k(D)=1\) and raise the rank bound to \(k+5\) for \(Y_t\).
For \(k=8,9,10\) the worst possible error has the form
\[
 \sup e_{k+5}(Y_t)=1-\frac{3}{\sqrt[3]{2}}t^{4/3}
                       +t^2\calB_{k,6}(t).
\]
The supremum ranges over all admissible matrices in all finite
dimensions, separately for each row. Theorem~\ref{t:main} gives the
following comparison as \(t\downarrow0\).
\[
\begin{array}{@{}cccl@{}}
\toprule
\text{Ranks} & \text{Singular value indices} & k/6 &
     \text{Asymptotics of }\calB_{k,6}(t)\\
\midrule
8\to13 & 9\to14 & 4/3 & \to 3\\
9\to14 & 10\to15 & 3/2 & \to 3.455943225316\ldots\\
10\to15 & 11\to16 & 5/3 & \liminf\ge3.46492951509,\quad
                            \limsup\le3.47257719\\
\bottomrule
\end{array}
\]
All three rows have the same leading loss. The two increases appear
at order \(t^2\). In the last row, even the lower limit exceeds the
middle limit by more than \(0.008986\).

Throughout, \(A\) and \(B\) are positive semidefinite matrices on
two finite-dimensional complex Hilbert spaces, and \(X\) is a
contraction from the second space to the first. List singular
values in decreasing order with multiplicities and append zeros.
Write
\[
 D=AX-XB,\qquad
 Y_z=(I+zA)^{-1}D(I+zB)^{-1}=g_z(A)X-Xg_z(B),
 \qquad g_z(x)=\frac{x}{1+zx}.
\]
For integers \(m\ge1,\ m\le k<2m\), define
\[
 E_{k,m}(z)=\sup\{s_{k+m}(Y_z):s_{k+1}(D)=1\}.
\]
The two dimensions are free. Each inverse is a contraction when
\(\Rea z>0\), so \(E_{k,m}(z)\le1\). Scaling both positive
matrices by \(d>0\) replaces the normalized optimum by
\(dE_{k,m}(zd)\) at input level \(d\).
Set
\begin{equation}\label{e:scales}
\begin{gathered}
 t=|z|,\quad c=\Rea z/t>0,\quad \eps=(t/c)^{1/3},\quad
 a_0=c^2\eps^4,\quad t^2=a_0\eps^2,\\
 u=\sqrt[3]2,\quad \eta=u^2,\quad \rho=2u,\quad \lambda=3/u,\qquad
 \calB_{k,m}(z)=\frac{E_{k,m}(z)-1+\lambda a_0}{t^2}.
\end{gathered}
\end{equation}
In particular \(\eta^2=\rho,\ \rho\eta=4,\ 2\lambda=3\eta\).

\begin{thm}\label{t:main}
Let \(\gamma,\gamma_2\) be the algebraic numbers of
Sections~\ref{s:root} and \ref{s:jump}. As \(\eps\to0\),
\begin{align*}
 \calB_{k,m}(z)&=3+o(1) &&(m\le k<3m/2),\\
 \calB_{k,m}(z)&=3+\gamma+o(1) &&(3m/2\le k<5m/3),\\
 3+\gamma_2-o(1)\ \le\ \calB_{k,m}(z)&\le 3.47257719+o(1)
 &&(5m/3\le k<2m).
\end{align*}
All errors are uniform in \(0<c\le1\) and in the indicated
integers, which may vary with \(\eps\). Here
\[
 \begin{gathered}
 0<\gamma-0.455943225316378877614738232782149109681<10^{-39},\\
 0.46492951509<\gamma_2<0.46492951510 .
 \end{gathered}
\]
\end{thm}

For example, \(E_{3,2}(z)-E_{1,1}(z)=\gamma t^2+o(t^2)\).
The pair \((k,m)=(8,5)\) lies in the second range, while
\((5,3)\) is in the last. The gap between the last lower
bound and the preceding limit exceeds \(0.008986\).
Some ranges can be empty for fixed \(m\). In the last range
we leave open the existence and value of the limit.

\subsection{The comparison problem}
Herrera \cite[Conjecture 1.8]{H} and Lazarevi\'c
\cite[Conjecture 6.1 and Proposition 6.2]{L} studied norm and
weak majorization inequalities. For \(t>0\), the result of
\cite{RH} includes
\[
 \sum_{j=1}^q s_j(Y_t)\le\sum_{j=1}^q g_t(s_j(D))
 \qquad(q\ge1).
\]
This inequality permits arbitrarily large initial input values.
Here only the first value after those \(k\) entries is prescribed.
Paper~62 of this series \cite{RC} determines the threshold for a
count increase and the optimal factor over all scales for a
single index \(j\ge3\). We determine the first loss and bound the next term at
small scales for \(m\le k<2m\). The proofs below are independent
of the comparison theorems in those papers.

\subsection{Where the integer ratios enter}
Suppose that a proposed upper bound fails. Intersecting a
positive spectral space with a subspace of codimension at most
\(k\) leaves \(m\) test directions. A second rank constraint
produces a space of dimension \(l=2m-k\). A coefficient greater
than three forces two maps on this space to have almost
orthogonal ranges in \(\C^m\). Thus \(2l\le m\). A coefficient
greater than \(3+\gamma\) forces two groups of \(l\) directions
to stay separated from the original tests. Counting row and
column dimensions together then gives \(m+2l\le k\).
For the reverse bounds, the first coefficient uses a three-by-two
example. For the second, two bounded singular directions share
one block. We construct such a block by matching a stationary
point of the upper estimate. A third family enforces eighteen
linear constraints to pair three directions simultaneously.

\section{A common algebraic point}\label{s:root}
We first record the scalar identities needed in both halves of
the proof. Take real parameters \(\mu>\xi^2\) and set
\begin{equation}\label{e:dualdef}
\begin{aligned}
 \alpha&=1-\xi^2/\mu,& W&=\rho\xi^2/(4\alpha\mu),&
 \Lambda&=\rho+W,\\
 c_0&=\eta W+\eta^2W^2/8,& A_*&=\mu\Lambda^2/(4\alpha),&
 b_*&=\xi\eta\Lambda/(4\alpha),\\
 B_*&=(\mu-\xi^2)/2,& b_0&=\Lambda(\eta\xi-1),&
 g_0&=\frac{A_*-b_0-2b_*}{4B_*},\\
 C&=B_*g_0^2,& n&=\mu g_0,&
 \tau&=n(A_*-2b_*)/A_* .
\end{aligned}
\end{equation}
We use only \(A_*>2b_*\) and \(b_0<0\), in addition to
\(\mu>\xi^2\). In particular \(g_0,\tau>0\). For two more
parameters \(0<\theta<1,\ h>0\) put
\begin{equation}\label{e:station}
\begin{split}
 \calD={}&-2(1-\theta)+
 \theta\{(1+\mu h^2)c_0+\Lambda h+C(1-\theta)\}\\
 &-\gamma(1+\mu\theta h^2).
\end{split}
\end{equation}

\begin{lem}\label{l:root}
There is a point satisfying these strict conditions where
\(\calD=0\) and its derivatives in \(\mu,\xi,\theta,h\) at fixed
\(\gamma\) all vanish. The box below singles out one such point.
With \(j_0'=\Lambda h/2\), it satisfies
\begin{align}
 \gamma&=c_0+\Lambda^2/(4\mu j_0')=C\theta^2-2,\label{e:gamma}\\
 (1-v)(Cv-2)+(c_0+j_0')v&=\gamma-C(v-\theta)^2
 \quad(v\in\R),\label{e:vertex}\\
 h&=\tfrac12g_0(1-\theta)(A_*/\Lambda-1).\label{e:scale}
\end{align}
\end{lem}
\begin{proof}
Write \(\mu=\rho^2 y,\ \xi=\rho x,\ h=H_0/\rho\).
Set \(\Delta_0=y-x^2,\ L_0=4y-3x^2\) and
\(R_0=y^2L_0+(1-4x)\Delta_0^2-2xy\Delta_0\).
Then \(\Lambda/\rho=L_0/(4\Delta_0)\) and
\(c_0=2((\Lambda/\rho)^2-1)\). Clearing denominators gives
\begin{align*}
 P_0=128\Delta_0^7\calD
  ={}&128\Delta_0^7\{-2(1-\theta)-\gamma(1+y\theta H_0^2)\}\\
 &+16\theta(1+yH_0^2)\Delta_0^5(L_0^2-16\Delta_0^2)\\
 &+32\theta L_0H_0\Delta_0^6+\theta(1-\theta)L_0^2R_0^2 .
\end{align*}
Take \(F_0=(P_0,\partial_yP_0,\partial_xP_0,\partial_\theta P_0,
\partial_{H_0}P_0)\). In the coordinate order \(y,x,\theta,H_0,\gamma\)
use the closed box of radius \(10^{-40}\) in the maximum norm
about the rational point \(v_0\) with entries
\[
\begin{array}{r}
1.534139413617886047495656282098454537800198595223\\
0.168611776086798622464812540516322229555939031796\\
0.864240689086482610246657136968562824549410166440\\
0.749293222642061284901559027873026303006004356620\\
0.455943225316378877614738232782149109681717968178 .
\end{array}
\]
For \(J_0=F_0'(v_0)\), rational elimination gives
\(\|J_0^{-1}\|_\infty<10^{-2}\) and
\(\|J_0^{-1}F_0(v_0)\|_\infty<10^{-47}\).
For each component of \(F_0\) sum
\(|a|r(r-1)2^{\max(0,r-2)}\) over its monomials of total degree
\(r\) and coefficient \(a\). The largest sum is
\(517683801088\). This bounds the sum of absolute second
derivatives for each component on the box, since every coordinate
has modulus below two. Thus \(v\mapsto v-J_0^{-1}F_0(v)\) is a
self-map of the box with Lipschitz constant below \(10^{-30}\).
The unique zero is nonsingular. Its coordinates are algebraic,
as it is an isolated simple zero of a rational polynomial system.
The fifth coordinate defines \(\gamma\).

For clarity, substitution with rational intervals gives
\[
\begin{array}{lll}
9.74117<\mu<9.74118&0.42487<\xi<0.42488&0.29735<h<0.29736\\
15.904<A_*<15.905&0.434<b_*<0.435&-0.825<b_0<-0.824\\
0.82936<g_0<0.82937&3.28812<C<3.28813&7.63710<\tau<7.63711 .
\end{array}
\]
For the bounds above use \(u_0<u<u_0+10^{-38}\), where
\[
 u_0=1.25992104989487316476721060727822835057 .
\]
Cubing both endpoints verifies this bracket.
Appendix~\ref{s:checks} details the arithmetic.

The \(h\)-derivative gives \(\gamma=c_0+\Lambda/(2\mu h)\).
The \(\theta\)-derivative gives \(2+c_0+j_0'+C(1-2\theta)=0\).
Substitution into \(\calD=0\) gives \eqref{e:gamma}
and completing the square gives \eqref{e:vertex}.
Finally scale \((\mu,\xi,h)\) to \((q^2\mu,q\xi,h/q)\).
Along this curve \(\alpha,W,\Lambda,c_0\) stay fixed and \(C\)
becomes
\[
 \frac{\{q^2A_*+\Lambda-q(A_*+\Lambda-4B_*g_0)\}^2}{16q^2 B_*}.
\]
Its derivative at one is \(g_0(A_*-\Lambda)/2\).
Differentiating \eqref{e:station} now gives \eqref{e:scale}.
\end{proof}

\section{Extracting the rank constraint}\label{s:extract}
Fix a real \(d>0\) and suppose along a sequence \(\eps\to0\) that
\begin{equation}\label{e:contrary}
 s_{k+1}(D)\le1,\qquad s_{k+m}(Y_z)>h_0=1-a_0 C_\eps,\qquad
 C_\eps=\lambda-(3+d)\eps^2 .
\end{equation}
We derive necessary conditions on \(d,k,m\). All estimates below
are uniform along such sequences. Their constants may depend on
\(d\) and the fixed scalar parameters. We use
\(\ip{x}{y}=\Rea(x^*y)\), retaining \(x^*y\) for complex
identities. Put
\[
 S=\eps A,\quad T=\eps B,\quad U=(I+S)^{-1},\quad V=(I+T)^{-1},
 \qquad P=XX^*,\quad Q=X^*X .
\]
Let \(D_0\) be obtained from \(D\) by setting singular values
strictly above one equal to zero. Then
\begin{equation}\label{e:rank}
 \begin{gathered}
 G=\eps(D-D_0),\qquad J=UGV=XV-UX-\eps UD_0V,\\
 \rank J=\rank G\le k,\qquad \|J\|\le2+\eps .
 \end{gathered}
\end{equation}

\subsection{Positive and nonpositive spectral spaces}
Write \(\Hil(F)=\left(\begin{smallmatrix}0&F\\F^*&0\end{smallmatrix}\right)\)
and
\[
 \calR(y)=|1+zy|^2=1+c^2(2\eps^3y+\eps^6y^2)
 \qquad(y\in\R).
\]
The positive eigenvalues of \(\Hil(F)\) are the nonzero singular
values of \(F\). Removing unitary factors and using congruence,
\eqref{e:contrary} gives a positive subspace of dimension \(k+m\)
for
\(\Hil(D)-h_0(\calR(A)\oplus\calR(B))\).
Map the subspace by \(U^{-1}\oplus V^{-1}\) and intersect its
image with the nonpositive spectral subspace of \(\Hil(J)\).
This intersection has dimension at least \(m\). Pull back an
\(m\)-dimensional subspace and parametrize it by a column of maps
\(\binom e f\) from \(\C^m\) with \(e^*e+f^*f=2I\).

When evaluating on one unit vector we keep the letters of the
maps for their values. The spectral inequality
\(\Hil(J)^2\le-(2+\eps)\Hil(J)\) on the nonpositive subspace gives
\begin{equation}\label{e:defect}
 \|UG f\|^2+\|VG^*e\|^2\le-2(2+\eps)\ip{e}{Gf}.
\end{equation}
Set
\[
 a=Se,\quad b=Tf,\quad
 \alpha_e=\ip{e}{a}/\eps^2,\quad \beta_f=\ip{f}{b}/\eps^2,
 \quad \calK=\frac{1-\ip{e}{D_0 f}}{a_0}
             -\frac{\ip{e}{G f}}{\eps a_0}.
\]
Both contributions to \(\calK\) are nonnegative. Extend scalar
forms homogeneously, replacing \(1\) in the numerator by the
squared norm of the direction. Positivity gives
\begin{equation}\label{e:budget}
 C_\eps\ge\calK+h_0\{\alpha_e+\beta_f+(\|a\|^2+\|b\|^2)/2\}.
\end{equation}
All these nonnegative terms are bounded. Moreover
\begin{equation}\label{e:D0}
 \|D_0 f-e\|+\|D_0^*e-f\|=O(\eps^2\sqrt{\calK}),\qquad
 \|e\|^2,\|f\|^2=1+O(\eps^2\sqrt{\calK}).
\end{equation}
Indeed each squared error is at most \(2(1-\ip{e}{D_0f})\).
Contractivity bounds the difference of the two norms by the
larger error.

\subsection{Corrected vectors}
Use \(g=Xf,\ h'=X^*e\) and the corrections
\[
 \bg=U(g+\eps e+Xb),\qquad \bh=V(h'+X^*a-\eps f).
\]
Here \(h'\) denotes a vector, while \(h\) in
Section~\ref{s:root} is a scalar. Since
\(g-\bg=U(Gf+\eps(D_0 f-e))\), \eqref{e:defect} and
\eqref{e:D0} give, also on the adjoint side,
\begin{equation}\label{e:corr}
\begin{aligned}
 \|\bg-g\|+\|\bh-h'\|&=O(\eps^{5/2}\sqrt{\calK}),\\
 S\bg&=\eps e+Xb+O(\eps^{5/2}\sqrt{\calK}),\\
 T\bh&=X^*a-\eps f+O(\eps^{5/2}\sqrt{\calK}).
\end{aligned}
\end{equation}
The last two equations follow from the definitions. This step
keeps the unbounded factors \(S,T\) off the error terms.

Put
\[
 \Delta=\|S^{1/2}(e/\eps-\eta\bg)\|^2+
        \|T^{1/2}(f/\eps+\eta\bh)\|^2,\qquad
 r_A=a-\eps\eta S\bg,\quad r_B=b+\eps\eta T\bh .
\]
For every fixed \(\tau>0\), spectral calculus gives
\begin{equation}\label{e:rf}
 \|(\tau+S)^{-1}r_A\|\le\eps\sqrt\Delta/(2\sqrt\tau),\qquad
 \|S^{1/2}(\tau+S)^{-1}r_A\|\le\eps\sqrt\Delta ,
\end{equation}
and the same bounds for \(T,r_B\). Expanding the squares uses
\begin{align*}
 \frac{\ip{a}{\bg}-\ip{b}{\bh}}{\eps}
 &=1-a_0\calK+O(\eps^{3/2}\sqrt{\calK}),\\
 \ip{\bg}{S\bg}+\ip{\bh}{T\bh}
 &=\ip{Pe}{a}+\ip{Qf}{b}+O(\eps^{5/2}\sqrt{\calK}).
\end{align*}
In the first line the uncorrected expression is \(\ip{e}{Df}\).
In the second, the terms with \(\eps\ip{e}{Xf}\) cancel.
Use \(\eta^2=\rho\), replace \(h_0\) in \eqref{e:budget} by
one at a cost \(O(\eps^4)\), and absorb
\(O(\eps^{3/2}\sqrt{\calK})\) into \(\calK/4+O(\eps^3)\).
We obtain
\begin{equation}\label{e:pre}
\begin{split}
 C_\eps\ge 2\eta+\tfrac34\calK+\Delta+
 \tfrac12(\|a\|^2+\|b\|^2)
 -\rho\ip{Pe}{a}-\rho\ip{Qf}{b}-O(\eps^3).
\end{split}
\end{equation}
The factor \(\sqrt{\calK}\) in the error is essential at
second order.

\subsection{Two defects}
Define
\begin{align*}
 \sigma_B&=\calK+\Delta+\|a-\rho(P-I/2)e\|^2
                    +\|(I-Q)^{1/2}h'\|^2+\|b\|^2,\\
 \sigma_A&=\calK+\Delta+\|b-\rho(Q-I/2)f\|^2
                    +\|(I-P)^{1/2}g\|^2+\|a\|^2.
\end{align*}
Use \((P-I/2)^2=I/4-P(I-P)\) and
\(\| (P-I/2)e\|^2=\|e\|^2/4-\|(I-Q)^{1/2}h'\|^2\).
Since \(2\eta-\rho^2/8=\lambda\), completion in
\eqref{e:pre} gives
\begin{equation}\label{e:single}
\begin{split}
 C_\eps-\lambda\ge{}&
 \tfrac12\calK+\Delta+\tfrac12\|a-\rho(P-I/2)e\|^2+
 \tfrac{\rho^2}2\|(I-Q)^{1/2}h'\|^2\\
 &+\tfrac12\|b\|^2-\rho\ip{Qf}{b}
 -\tfrac{\rho}2\eps^2\alpha_e-O(\eps^3).
\end{split}
\end{equation}
Here \eqref{e:D0} costs at most
\(\calK/4+O(\eps^4)\). Interchange the two spaces and replace
\(X\) by \(-X^*\) to obtain the other inequality. This operation
interchanges \(e,f\), sends \(g,h'\) to \(-h',-g\), and
interchanges \(r_A,r_B\).

\section{Two tests of one kernel equation}\label{s:kernel}
Fix \(\tau>0\). For \(x,y\in\C^m\) put
\[
 v=r_B x,\qquad w=r_A y,\qquad
 j=\eps^{-1}(\tau+T)^{-1}v,\qquad
 i=\eps^{-1}(\tau+S)^{-1}w.
\]
Since \(\rank G\le k\), the equation
\begin{equation}\label{e:kernel}
 G(\bh y+j)=0
\end{equation}
has a solution space of dimension at least \(l=2m-k>0\).
Take an \(l\)-dimensional subspace \(\calL\) of solutions. On
\(\calL\) put \(r=\eps x,\ s=\eps y\) and give it the norm
specified by
\begin{equation}\label{e:unit}
 \|(x,y)\|_{\calL}^2=\|r\|^2+\|s\|^2+\sigma_B[x]+\sigma_A[y].
\end{equation}
Brackets denote evaluation of a quadratic form. We work on its
unit sphere. For example \(e_r=er\) and \(h'_s=h's\).
All vector bounds uniform on the unit sphere are operator norm
bounds for the corresponding linear maps. The nonlinear
projections introduced below will only be used pointwise.

\subsection{Bounds on the two components}
From \eqref{e:rf} and \eqref{e:unit} we have
\[
 \Delta[x],\Delta[y],\|bx\|^2,\|ay\|^2\le1,\quad
 4\tau\|j\|^2\le\Delta[x],\quad 4\tau\|i\|^2\le\Delta[y].
\]
Also \(v,w=O(1)\) by \eqref{e:corr} and \(\|r\|,\|s\|\le1\).
For arbitrary test vectors \(z_1,z_2\),
\begin{equation}\label{e:arbitrary}
 |z_1^*v|\le\eps\|T^{1/2}z_1\|\sqrt{\Delta[x]},\qquad
 |z_2^*w|\le\eps\|S^{1/2}z_2\|\sqrt{\Delta[y]} .
\end{equation}
For instance \(v=T(f_x+\eps\eta\bh_x)\).
We have \(\sigma_B[r],\sigma_A[s]\le\eps^2\), so
\begin{equation}\label{e:near}
\begin{aligned}
 a_r&=\rho(P-I/2)e_r+O(\eps),& (I-Q)h'_r&=O(\eps),& b_r&=O(\eps),\\
 b_s&=\rho(Q-I/2)f_s+O(\eps),& (I-P)g_s&=O(\eps),& a_s&=O(\eps).
\end{aligned}
\end{equation}
Thus \(X^*a_r=u h'_r+O(\eps),\ Xb_s=u g_s+O(\eps)\).
The errors in \eqref{e:corr} on \(r,s\) are \(O(\eps^{7/2})\).
It follows that
\begin{equation}\label{e:spectral}
 S\bg_r,\ T\bh_s=O(\eps),\qquad
 S\bg_s=u g_s+O(\eps),\quad T\bh_r=u h'_r+O(\eps).
\end{equation}
In particular \(\alpha_e[r],\beta_f[s]=O(\eps)\) by
\(\Delta[r],\Delta[s]\le\eps^2\). Cauchy--Schwarz gives
\(g_r^*a_r=o(\eps),\ (h'_s)^* b_s=o(\eps)\).
Furthermore \eqref{e:rf} and \eqref{e:spectral} give
\begin{equation}\label{e:ab}
 (\tau+S)^{-1}a_r,\ (\tau+T)^{-1}b_s=O(\eps^2).
\end{equation}
The same bound holds with one in place of \(\tau\).

The definitions of \(v,w\) imply
\[
 b_r/\eps=v-2h'_r+O(\eps),\qquad a_s/\eps=w+2g_s+O(\eps).
\]
Use \eqref{e:arbitrary} first on corrected vectors to get
\((h'_r)^*v,g_s^*w=O(\eps)\). Also \eqref{e:near} and
\(\ip{e_r}{a_r}=O(\eps^2)\) give
\(\|h'_r\|^2=\|r\|^2/2+O(\eps)\), and likewise for \(g_s\).
Consequently
\begin{equation}\label{e:twosmall}
 \frac{\|b_r\|^2}{2\eps^2}=\|r\|^2+\|v\|^2/2+o(1),\quad
 \frac{\|a_s\|^2}{2\eps^2}=\|s\|^2+\|w\|^2/2+o(1).
\end{equation}

\subsection{Orthogonality for independent directions}
From \eqref{e:spectral}, with \(v_0=(1+u)^{-1}\),
\begin{equation}\label{e:resmodes}
 Ug_r=g_r+O(\eps),\quad Ug_s=v_0g_s+O(\eps),\quad
 Vh'_r=v_0h'_r+O(\eps),\quad Vh'_s=h'_s+O(\eps).
\end{equation}
Since \(U,V\) are self-adjoint, \(g_r^*g_s,(h'_r)^*h'_s=O(\eps)\)
as operators on \(\calL\). Here the two factors may be
evaluated on different unit vectors. Also \(a_r^*e_s=O(\eps^2)\)
by \(\|S^{1/2}e\|=O(\eps)\). Inserting \eqref{e:near} gives
\(e_r^*e_s=O(\eps)\). By \(e^*e=I+O(\eps^2)\) we have
\begin{equation}\label{e:rs}
 r^*s=O(\eps)\quad\text{in operator norm on }\calL.
\end{equation}

\subsection{The linear terms}
Put \(F=\|g_r\|,\ H=\|h'_s\|\) and define
\[
 \vartheta=F^2/\|f_r\|^2,\quad \varphi=H^2/\|e_s\|^2,\quad
 K_1=Qf_r-\vartheta f_r,\quad N_1=Pe_s-\varphi e_s .
\]
Use zero for a ratio with zero denominator. Both ratios are in
\([0,1]\). Set \(U_1=X^*w,\ V_1=Xv\). By \eqref{e:arbitrary}
and \eqref{e:spectral},
\[
 f_r^*U_1=g_r^*w=o(1),\quad e_s^*V_1=(h'_s)^*v=o(1),\quad
 f_r^*j,\ e_s^*i=o(1).
\]
Indeed \(\tau f_r^*j=f_r^*v/\eps-b_r^*j=O(\eps)\), and
similarly for \(i\). Define
\[
 L_R=\eps^{-1}\ip{Q f_r}{v},\qquad
 L_L=\eps^{-1}\ip{P e_s}{w},\qquad
 T_1=\ip{K_1}{U_1}-\ip{N_1}{V_1}.
\]
We claim that
\begin{align}
 L_R&=-T_1+\tau\ip{K_1}{j}-\ip{g_r}{D_0h'_s}+o(1),\label{e:LR}\\
 L_L&=-\ip{U_1}{j}+\tau\ip{N_1}{i}+\ip{i}{V_1}+o(1).
 \label{e:LL}
\end{align}
To see this, use \(G(\bh_s+\eps j)=0\) and
\[
 \frac{S\bg_r}{\eps}=(I-2P)e_r+V_1+O(\eps),\qquad
 \frac{T\bh_s}{\eps}=(2Q-I)f_s+U_1+O(\eps).
\]
Test with \(\bg_r\), divide by \(\eps\), and use
\(Tj=v/\eps-\tau j\). The terms
\(e_r^*(I-2P)Xh'_s\) and \(f_r^*Q(2Q-I)f_s\)
are \(O(\eps)\) by \eqref{e:near} and \eqref{e:resmodes}.
Replacing \(\bg_r\) next to \(Tj\) costs \(o(1)\) by
\eqref{e:corr}. Taking real parts gives \eqref{e:LR}.
Test the same equation with \(i\), this time without division.
Since \(Si=w/\eps-\tau i\), the first term gives
\(L_L+\ip{U_1}{j}-\tau\ip{N_1}{i}+o(1)\).
The second contributes \(-\ip{i}{V_1}+o(1)\), proving
\eqref{e:LL}. In particular \(L_R,L_L=O(1)\), and
\begin{equation}\label{e:Lin}
 L_R+\mu L_L\le FH-T_1+\ip{j}{\tau K_1-\mu U_1}
                     +\mu\ip{i}{\tau N_1+V_1}+o(1).
\end{equation}

\section{The mixed quadratic form}\label{s:mixed}
Write \(\Rea M=(M+M^*)/2\) for square matrices. By
\eqref{e:pre} the following Hermitian form on \(\C^m\) satisfies
\begin{equation}\label{e:form}
 \calE=\Delta+\tfrac12(a^*a+b^*b)-\rho\Rea(e^*Pa+f^*Qb)
       +\{\rho^2/8+(3+d)\eps^2\}I\le O(\eps^3)I .
\end{equation}
We compute its restriction to the directions \(r,s\) associated
with a unit vector of \(\calL\). The coefficient of the mixed
term will be a free parameter.

\subsection{The two diagonals}
Use the bounded vectors
\begin{align*}
 A_r&=\eps^{-1}(a_r-\rho(P-I/2)e_r),&
 D_r&=\rho\eps^{-1}(I-Q)^{1/2}h'_r,\\
 B_s&=\eps^{-1}(b_s-\rho(Q-I/2)f_s),&
 D'_s&=\rho\eps^{-1}(I-P)^{1/2}g_s .
\end{align*}
On the orthogonal direct sum put
\begin{align*}
 Z_r&=((I-P)g_r,(I-Q)^{1/2}(Q-I/2)f_r),\\
 J_r&=((I/2-P)g_r,(I-Q)^{1/2}Q f_r).
\end{align*}
Define \(Z'_s,J'_s\) by replacing \(P,Q,g_r,f_r\) with
\(Q,P,h'_s,e_s\) in that order. Let
\[
 R=(A_r,D_r)-4Z_r,\qquad L=(B_s,D'_s)+4Z'_s .
\]
Using \(XQ=PX\) gives
\begin{equation}\label{e:Z}
 \|Z_r\|^2=(\|f_r\|^2-F^2)/4,\quad
 \|J_r\|^2=F^2/4,\quad J_r^*Z_r=0 ,
\end{equation}
and likewise on the other side. For instance the last identity
is \(q(1-q)(1/2-q)+(1-q)q(q-1/2)=0\) applied to \(Q\).
Also
\begin{equation}\label{e:inner}
 J_r^*(w,0)=-K_1^*U_1+o(1),\qquad
 (J'_s)^*(v,0)=-N_1^*V_1+o(1)
\end{equation}
by \(f_r^*U_1,e_s^*V_1=o(1)\).

Write \(b_r=\eps v-\eps\eta T\bh_r\). By \eqref{e:corr},
\begin{align}
 \frac{\ip{Q f_r}{b_r}}{\eps^2}
 &=L_R+\eta F^2-\frac{\eta}{\eps}\ip{Pg_r}{a_r}+o(1)\notag\\
 &=L_R+\eta F^2+\eta\ip{Z_r}{(A_r,D_r)}+o(1).
 \label{e:qf}
\end{align}
In the second line use \(g_r^*a_r=o(\eps)\) and insert the
definition of \(A_r\) into \(\ip{(I-P)g_r}{a_r}\).
Completing the square as in \eqref{e:single}, now for the exact
form \eqref{e:form}, costs \(o(\eps^2)\) before division since
\(\calK[r]\le\eps^2\), \(\alpha_e[r]=O(\eps)\).
The terms involving \(A_r,D_r\) combine to
\[
 \tfrac12\|(A_r,D_r)\|^2-4\ip{Z_r}{(A_r,D_r)}
 =\tfrac12\|R\|^2-2(\|f_r\|^2-F^2).
\]
With \eqref{e:twosmall} and \(\rho\eta=4\) this gives
\begin{align}
 \eps^{-2}\calE[r]
 &= d\|r\|^2+2(\|r\|^2-F^2)+\Delta[x]\notag\\
 &\quad+\tfrac12(\|v\|^2+\|R\|^2)-\rho L_R+o(1),\label{e:diagR}\\
 \eps^{-2}\calE[s]
 &= d\|s\|^2+2(\|s\|^2-H^2)+\Delta[y]\notag\\
 &\quad+\tfrac12(\|w\|^2+\|L\|^2)-\rho L_L+o(1).\label{e:diagL}
\end{align}
The sign in \(L\) comes from exchanging the spaces with
\(-X^*\) in place of \(X\).

\subsection{Two energies}
Define \(G_r=S^{1/2}\bg_r/\eps,\ H_s=T^{1/2}\bh_s/\eps\).
Then
\begin{align}
 \|G_r\|^2&=L_R+\eta F^2+\eta\ip{J_r}{R}+o(1),\label{e:energyR}\\
 \|H_s\|^2&=L_L+\eta H^2-\eta\ip{J'_s}{L}+o(1).\label{e:energyL}
\end{align}
Indeed \eqref{e:corr} gives
\(\|G_r\|^2=\ip{g_r}{e_r}/\eps+\ip{Qf_r}{b_r}/\eps^2+o(1)\).
Using \(g_r^*a_r=o(\eps)\) in the definition of \(A_r\) yields
\[
 \frac{\ip{g_r}{e_r}}{\eps}=
 \frac2\rho\big\{\ip{(I-Q)^{1/2}f_r}{D_r}
                 -\ip{g_r}{A_r}\big\}+o(1).
\]
Add \eqref{e:qf}, use \(2/\rho=\eta/2\) and then
\(J_r^*Z_r=0\). This proves \eqref{e:energyR}.
The exchange of spaces gives \eqref{e:energyL}.
In particular both energies are bounded.

\subsection{The off-diagonal term}
Define the four bounded vectors
\[
 \begin{array}{ll}
 p=T^{1/2}(f_r/\eps+\eta\bh_r)/\eps,&
 p'=T^{1/2}(f_s/\eps+\eta\bh_s)/\eps,\\
 q=S^{1/2}(e_s/\eps-\eta\bg_s)/\eps,&
 q'=S^{1/2}(e_r/\eps-\eta\bg_r)/\eps .
 \end{array}
\]
Thus \(T^{1/2}p=v/\eps,\ S^{1/2}q=w/\eps\).
The two diagonals of \(\Delta/\eps^2\) are
\(\|p\|^2+\|q'\|^2\) and \(\|q\|^2+\|p'\|^2\).
The upper off-diagonal entry is \((q')^*q+p^*p'\).
For \(\calE_0=\calE-\Delta\) we claim that
\begin{equation}\label{e:off}
 2r^*\calE_0s/\eps^2=
 A_r^*w+v^*B_s+\eta(G_r^*q-p^*H_s)+o(1).
\end{equation}
To verify it, first note that \(e_r^*a_s,b_r^*f_s=o(\eps^2)\)
by \(\alpha_e[r],\beta_f[s]=O(\eps)\) and Cauchy--Schwarz.
Pair the terms of \eqref{e:form} using \eqref{e:rs} to get
\begin{align*}
 2r^*\calE_0s={}&\eps(A_r^*a_s+b_r^*B_s)
 -\rho(a_r^*Pe_s+f_r^*Qb_s)+\tfrac{\rho^2}4r^*s+o(\eps^2).
\end{align*}
By \eqref{e:corr},
\[
 a_r^*Pe_s+f_r^*Qb_s
   =\bh_r^*T\bh_s+\bg_r^*S\bg_s+o(\eps^2).
\]
The two terms \(\eps f_r^*h'_s\) and \(-\eps g_r^*e_s\) cancel.

Next, \(e_s^*D f_r=s^*r+o(\eps^2)\), and the same holds
with \(r,s\) reversed. Indeed \(e_s^*D_0 f_r\) differs from
both \(e_s^*e_r\) and \(f_s^*f_r\) by \(O(\eps^3)\) by
\eqref{e:D0}, and their mean is \(s^*r\).
Also \(\|UG f_r\|=O(\eps^{7/2})\) by \eqref{e:defect} and
\(\|U^{-1}e_s\|=O(1)\). Conjugating the first equality and using
\(a_s/\eps=w+\eta S\bg_s,\ b_r/\eps=v-\eta T\bh_r\)
now gives
\[
 r^*s=\bg_r^*w-v^*\bh_s+
        \eta(\bg_r^*S\bg_s+\bh_r^*T\bh_s)+o(\eps^2).
\]
Since \(\rho/\eta=\rho^2/4=\eta\), the \(r^*s\) term cancels.
Finally \(A_r^*g_s-(h'_r)^*B_s=e_r^*D f_s=o(1)\) by
\((P-I/2)X=X(Q-I/2)\). Substitution of
\(a_s/\eps=w+2g_s+O(\eps)\) and \(b_r/\eps=v-2h'_r+O(\eps)\)
proves \eqref{e:off}.

\section{A two-by-two spectral bound}\label{s:master}
Use the parameters in \eqref{e:dualdef}. The choice of \(\tau\)
in Section~\ref{s:kernel} is now the value in that display.
Set
\[
 \mathcal A=d(\|r\|^2+\mu\|s\|^2)+2(\|r\|^2-F^2)+
                       2\mu(\|s\|^2-H^2).
\]
For a positive semidefinite matrix \(M\), write
\(R_M=M^{1/2}(\tau+M)^{-1}\). Given \(K,U'\) and a real \(b'\),
put \(Z=\tau K-\mu U'\) and define
\begin{equation}\label{e:phi}
\begin{split}
 \Phi(M,K,U',b')={}& b_0\ip{K}{U'}-B_*(b')^2+
             \frac{\Lambda^2}{4\alpha}\|R_M Z\|^2\\
 &+\frac{\xi\eta\Lambda}{2\alpha}\ip{Z}{(\tau+M)^{-1}U'} .
\end{split}
\end{equation}
Abbreviate
\(\Phi_R=\Phi(T,K_1,U_1,\|w\|)\) and
\(\Phi_L=\Phi(S,N_1,-V_1/\mu,\|v\|/\mu)\).

\begin{lem}\label{l:master}
Under \eqref{e:contrary}, uniformly for the unit vectors of
\(\calL\),
\begin{align}
 \mathcal A&\le\Lambda FH+c_0(F^2+\mu H^2)+\Phi_R+\mu\Phi_L+o(1),
 \label{e:master}\\
 \Phi_R&\le C F^2(1-\vartheta)+o(1),\qquad
 \Phi_L\le C H^2(1-\varphi)+o(1).\label{e:cap}
\end{align}
Moreover \(\|r\|^2+\mu\|s\|^2\) is bounded away from zero.
\end{lem}
\begin{proof}
Take the trace of the two-by-two compression of \(\calE/\eps^2\)
on \(r,s\) against
\(\left(\begin{smallmatrix}1&\xi\\ \xi&\mu\end{smallmatrix}\right)>0\).
This trace is at most \(O(\eps)\) by \eqref{e:form}.
Completing the squares in \(p',q'\) leaves at least
\(\alpha(\|p\|^2+\mu\|q\|^2)\) from \(\Delta\).
Furthermore
\[
 \Rea(A_r^*w+v^*B_s)=
  \ip{R}{(w,0)}+\ip{L}{(v,0)}-4T_1+o(1)
\]
by the definitions of \(Z_r,Z'_s\) and the orthogonality in
Section~\ref{s:kernel}. Put \(L_0=L_R+\mu L_L\).
Equations \eqref{e:diagR}, \eqref{e:diagL}, \eqref{e:off} give
\begin{align*}
 \mathcal A\le{}&\rho L_0+4\xi T_1
   -\tfrac12(\|v\|^2+\mu\|w\|^2)
   -\tfrac12(\|R\|^2+\mu\|L\|^2)\\
 &-\xi\{\ip{R}{(w,0)}+\ip{L}{(v,0)}\}
   -\alpha(\|p\|^2+\mu\|q\|^2)\\
 &+\xi\eta(\ip{p}{H_s}-\ip{G_r}{q})+o(1).
\end{align*}
Split \(\rho L_0=\Lambda L_0-W L_0\) and apply
\eqref{e:Lin} to the first term alone. Since \(j=R_Tp,\ i=R_Sq\),
completion in \(p,q\) gives
\begin{align*}
 &\frac{\|\Lambda R_T(\tau K_1-\mu U_1)+\xi\eta H_s\|^2}{4\alpha}
 +\frac{\|\mu\Lambda R_S(\tau N_1+V_1)-\xi\eta G_r\|^2}{4\alpha\mu}.
\end{align*}
The pure energy terms are \(W(\|G_r\|^2+\mu\|H_s\|^2)\).
Using \eqref{e:energyR}--\eqref{e:energyL} cancels \(-W L_0\).
Completing the two remaining squares in \(R,L\) gives
\[
 \tfrac12\|W\eta J_r-\xi(w,0)\|^2+
 \tfrac1{2\mu}\|\mu W\eta J'_s+\xi(v,0)\|^2 .
\]
Their mixed terms sum to \(W\eta\xi T_1+o(1)\) by \eqref{e:inner}.
For the first two squares use
\[
 R_T H_s=(\tau+T)^{-1}U_1+o(1),\qquad
 R_S G_r=(\tau+S)^{-1}V_1+o(1).
\]
Indeed \(T\bh_s/\eps=2b_s/\rho+U_1+O(\eps)\) and
\(S\bg_r/\eps=-2a_r/\rho+V_1+O(\eps)\), so \eqref{e:ab} applies.
Collecting the coefficients, including
\(-\Lambda+4\xi+W\eta\xi=b_0\), gives \eqref{e:master}.

\smallskip
\noindent\emph{The spectral matrix.}
For a spectral value \(y\ge0\), let \(x=y/(\tau+y)\),
\(\kappa=\mu/\tau,\ a_*=A_*/\kappa,\ a_x=a_*x(1-x)\).
The matrix of \(\Phi+B_*(b')^2\) on the pair \(K,U'\) is
\[
 M_x=\begin{pmatrix}
 a_x&b_0/2-\kappa a_x+b_*(1-x)\\
 b_0/2-\kappa a_x+b_*(1-x)&
                   \kappa^2a_x-2\kappa b_*(1-x)
 \end{pmatrix}.
\]
Put \(Z_x=\left(\begin{smallmatrix} C&-B_*g_0\\
-B_*g_0&B_*\end{smallmatrix}\right)-M_x\).
Since \(\kappa=A_*/(g_0(A_*-2b_*))\), expansion yields
\begin{equation}\label{e:square}
\begin{aligned}
 \det Z_x&=\frac{-b_0}{4(A_*-2b_*)}
             \{A_*-2(A_*-b_*)x\}^2,\\
 (Z_x)_{11}&\ge C-a_*/4=-g_0 b_0/4>0,\\
 (Z_x)_{22}&\ge B_*-
  \frac{(\kappa^2 a_*-2\kappa b_*)^2}{4\kappa^2a_*}
  =-b_0/(4g_0)>0 .
\end{aligned}
\end{equation}
Hence \(Z_x\ge0\). It has kernel spanned by \((1,-g_0)^t\)
at \(y=n\). This choice of the spectral parameter will also
occur in the construction.

By functional calculus,
\[
 \Phi_R\le\|\sqrt C\,K_1-\sqrt{B_*}\,U_1\|^2-B_*\|w\|^2.
\]
Expand \(K_1=Qf_r-\vartheta f_r\) using \(f_r^*U_1=o(1)\).
Since \(Qf_r=X^*g_r,\ U_1=X^*w\), contractivity bounds the
right side by
\[
 \|\sqrt C\,g_r-\sqrt{B_*}\,w\|^2-C\vartheta^2\|f_r\|^2
                   -B_*\|w\|^2+o(1)=C F^2(1-\vartheta)+o(1).
\]
The other estimate follows with \(X\) in place of \(X^*\)
and \(-v/\mu\) in place of \(w\). No lower bound on the
projection denominators was used.

\smallskip
\noindent\emph{Nondegeneracy.}
If \(\|r\|+\|s\|\to0\) on a subsequence, then \(F,H,K_1,N_1\to0\).
The uniform gap in \((Z_x)_{22}\) and \(\|U_1\|\le\|w\|\),
\(\|V_1\|\le\|v\|\) imply
\(\Phi_R+\mu\Phi_L\le-c_*(\|w\|^2+\|v\|^2)+o(1)\)
for some \(c_*>0\). Thus \eqref{e:master} forces \(w,v\to0\).
Equations \eqref{e:LR}--\eqref{e:LL} give \(L_R,L_L\to0\).
By \eqref{e:qf}, \(\ip{Qf_r}{b_r}/\eps^2\to0\) since
\(\|Z_r\|=O(\|r\|)\). The exchanged statement holds on \(s\).
Apply \eqref{e:single} homogeneously to \(r\), divide by
\(\eps^2\) and use \(\alpha_e[r]=O(\eps)\).
All the nonnegative terms tend to zero, so \(\sigma_B[x]\to0\).
The exchanged argument gives \(\sigma_A[y]\to0\), contrary
to \eqref{e:unit}.
\end{proof}

\section{Three consequences for the indices}\label{s:indices}
We finish the upper bounds. The definitions give
\(F^2=\vartheta\|r\|^2+o(1)\) and
\(H^2=\varphi\|s\|^2+o(1)\). We choose the parameters of
Lemma~\ref{l:master} separately for each conclusion. The space
\(\calL\) is chosen after \(\tau\) is fixed.

\subsection{The first obstruction}
Take \(\mu=\eta,\ \xi=0\), so
\(\tau=\Lambda=\rho,\ c_0=0,\ C=2\).
Combining \eqref{e:master} and \eqref{e:cap} gives
\[
 d(\|r\|^2+\eta\|s\|^2)+
 2\{(1-\vartheta)^2\|r\|^2+\eta(1-\varphi)^2\|s\|^2\}
 \le \rho FH+o(1).
\]
For \(d>0\), nondegeneracy forces both \(F,H\) to be bounded
away from zero on the unit sphere. Hence each of \(r,s\) as
a map from \(\calL\) to \(\C^m\) is bounded below.
By \eqref{e:rs}, the Gram matrix of \([r,s]\) has invertible
diagonal blocks with bounded inverses and off-diagonal blocks
tending to zero in norm. Thus \(2l\le m\), or \(2k\ge3m\).
This proves the first upper bound.

\subsection{A bound throughout the range}
Choose \(\mu=8.772237,\ \xi=0.438651\) as exact rationals,
with \(\tau\) given by \eqref{e:dualdef}.
Use \(\Lambda FH\le\Lambda(F^2+\mu H^2)/(2\sqrt\mu)\)
and set \(q_0=c_0+\Lambda/(2\sqrt\mu)\).
By Lemma~\ref{l:master},
\begin{align*}
 d&\le\max_{0\le v\le1}\{(1-v)(Cv-2)+q_0v\}+o(1)\\
  &=q_0+\frac{(C-2-q_0)^2}{4C}+o(1).
\end{align*}
Indeed the two components are bounded by this same quadratic
at \(\vartheta,\varphi\), respectively. The strict parameter
conditions hold. Direct interval substitution gives
\[
 \begin{gathered}
 2.96464<C<2.96465,\qquad 0.45026<q_0<0.45027,\\
 0.472577187913496<q_0+\frac{(C-2-q_0)^2}{4C}<0.472577187913497 .
 \end{gathered}
\]
In particular \(C>2+q_0\), so the vertex lies in \((0,1)\).
This rules out every fixed \(d>0.47257719\).

\subsection{A spectral inequality with a third vector}
Now fix the parameters of Lemma~\ref{l:root} and suppose
\(d>\gamma\). On the original space \(\C^m\) and on the kernel
space \(\calL\), respectively, consider
\begin{equation}\label{e:oldnew}
 \begin{aligned}
 L_A&=(I-V)h',& L_B&=(I-U)g,\\
 \widetilde K&=(I-V)Q f_r,& \widetilde N&=(I-U)P e_s .
 \end{aligned}
\end{equation}
We will show that a unit direction of \(\calL\) cannot
produce a value of \(\widetilde K\) close to \(L_A x\) for
bounded \(x\), and likewise for \(\widetilde N,L_B\).
This requires a stronger estimate than the separate bounds
in \eqref{e:cap}.

Set
\[
 c_*=\frac{12}5,\quad d_*=-\frac52,\quad f_*=\frac12,\quad
 r_*=\frac3{10},\qquad
 Z=\begin{pmatrix}c_*&d_*&f_*\\d_*&B_*&0\\f_*&0&r_*\end{pmatrix}.
\]
Since \(c_*-d_*^2/B_*-f_*^2/r_*>0.259\), we have \(Z>0\).
For \(y\ge0,\ x=y/(\tau+y)\), define
\(C_y=\left(\begin{smallmatrix}1&0\\0&1\\ y&0\end{smallmatrix}\right)\).
The matrix of Section~\ref{s:master} obeys
\begin{equation}\label{e:third}
 M_x+\diag(2\rho r_*y,0)\ \le\ C_y^* Z C_y .
\end{equation}
Here is an arithmetic verification on the full half-line.
The second diagonal entry of the difference is the same as
in \eqref{e:square} and exceeds \(0.248\). Put
\(d'=d_*-b_0/2,\ G(y)=c_*+(2f_*-2\rho r_*)y+r_*y^2\).
The determinant multiplied by \((\tau+y)^2\) is
\begin{align*}
 p(y)={}&G(y)\{B_*(\tau+y)^2-\kappa^2 a_*\tau y+
                        2\kappa b_*\tau(\tau+y)\}\\
       &-(B_*+2\kappa d')a_*\tau y-\{d'(\tau+y)-b_*\tau\}^2 .
\end{align*}
For \(p(y)=\sum_{j=0}^4 p_jy^j\), rational interval arithmetic
on the box of Section~\ref{s:root} gives
\[
 \begin{array}{r@{\ <\ }c@{\ <\ }l@{\qquad}r@{\ <\ }c@{\ <\ }l}
 453.24660&p_0&453.24661&-380.57177&p_1&-380.57176\\
 147.76465&p_2&147.76466&-24.47797&p_3&-24.47796\\
 1.43409&p_4&1.43410&&&
 \end{array}
\]
Set \(q=p_3/(2p_4)\). Write
\(p(y)=p_4(y^2+qy+12)^2+f_2y^2+f_1y+f_0\), where
\[
 f_2=p_2-p_4(q^2+24),\qquad f_1=p_1-12p_3,\qquad f_0=p_0-144p_4 .
\]
Substitution gives \(f_2>8.89\) and \(4f_2f_0-f_1^2>1237\).
Thus \eqref{e:third} holds.

\subsection{Separation of directions}
For bounded \(x\in\C^m\), the inequality
\eqref{e:single} and its exchanged version imply
\begin{equation}\label{e:sigmacontrol}
 \begin{aligned}
 \|a_x\|^2\le\sigma_A[x]&\le2\rho\ip{h'_x}{X^*a_x}+O(\eps^2),\\
 \|b_x\|^2\le\sigma_B[x]&\le2\rho\ip{g_x}{Xb_x}+O(\eps^2).
 \end{aligned}
\end{equation}
On the original unit sphere \(\sigma_A+\sigma_B\) is bounded
below. Otherwise \(a,\ a-\rho(P-I/2)e,\ (I-Q)^{1/2}h'\) all
tend to zero on some unit vectors, contradicting
\(\|(P-I/2)e\|^2=\|e\|^2/4-\|(I-Q)^{1/2}h'\|^2\).

\begin{lem}\label{l:sep}
Along the sequence with \(d>\gamma\) there cannot exist unit
vectors \(y\in\calL\) and bounded vectors \(x\in\C^m\) with
\(\widetilde K y-L_A x=o(1)\) or
\(\widetilde N y-L_B x=o(1)\).
\end{lem}
\begin{proof}
Suppose the first relation holds and evaluate the kernel
variables on \(y\). Since \((I-V)f_r=O(\eps)\) and
\(\bh_x-h'_x=o(1)\), we have \((I-V)(K_1-\bh_x)=o(1)\).
To compare the energies use
\[
 K'=VK_1+(I-V)\bh_x .
\]
Then \(K'=K_1+o(1)\) and
\(TK'-T\bh_x=(I-V)(K_1-\bh_x)=o(1)\), since \(TV=I-V\).
In particular \(TK'=X^*a_x+o(1)\) by \eqref{e:corr}.
Furthermore
\[
 (K'-\bh_x)^*T\bh_x=(K_1-\bh_x)^*(I-V)\bh_x=o(1).
\]
The boundedness of \(K',T\bh_x\) and \eqref{e:sigmacontrol}
now imply
\begin{equation}\label{e:closecost}
 \|a_x\|^2\le2\rho\ip{K'}{TK'}+o(1).
\end{equation}
This replacement controls the image under \(T\) even when
a small component of \(K_1-\bh_x\) lies at very high spectrum.

Write \(\mathcal Z(v_1,v_2,v_3)=\sum_{i,j}Z_{ij}\ip{v_i}{v_j}\).
Since \(M_x\) is bounded uniformly on \(0\le x\le1\), replacing
\(K_1\) by \(K'\) in \(\Phi_R\) costs \(o(1)\). Apply
\eqref{e:third} by functional calculus to \(T\) to get
\[
 \Phi_R+2\rho r_*\ip{K'}{TK'}
 \le\mathcal Z(K',U_1,TK')-B_*\|w\|^2+o(1).
\]
We have \(g_r^*a_x=(S\bg_r)^*e_x+o(1)=o(1)\) by
\eqref{e:spectral} and \(g_r^*w=o(1)\).
Thus \(f_r\) has inner products \(o(1)\) with \(X^*a_x,X^*w\).
As \(K'=X^*g_r-\vartheta f_r+o(1)\), we obtain
\begin{align*}
 \mathcal Z(K',U_1,TK')
 &=\mathcal Z(X^*g_r,X^*w,X^*a_x)-c_*\vartheta F^2+o(1)\\
 &\le\mathcal Z(g_r,w,a_x)-c_*\vartheta F^2+o(1)\\
 &=c_*F^2(1-\vartheta)+B_*\|w\|^2+r_*\|a_x\|^2+o(1).
\end{align*}
The inequality follows by factoring \(Z\ge0\) and applying
contractivity to each linear combination. The last line uses
\(Z_{23}=0\). By \eqref{e:closecost} this proves
\(\Phi_R\le c_* F^2(1-\vartheta)+o(1)\). Under the second
relation in the lemma the same argument replaces
\(T,V,K_1,g_r,f_r,w,a_x\) by
\(S,U,N_1,h'_s,e_s,-v/\mu,b_x\), and \(X^*\) by \(X\).
Here \((h'_s)^*b_x=o(1)\) follows from \(T\bh_s=O(\eps)\).
The result is \(\Phi_L\le c_*H^2(1-\varphi)+o(1)\).

If the improved estimate holds on the left, split
\(\Lambda FH\le j_0'F^2+\Lambda^2 H^2/(4j_0')\).
Equations \eqref{e:master}, \eqref{e:gamma} and
\eqref{e:vertex} give
\begin{align*}
 d(\|r\|^2+\mu\|s\|^2)
 &\le\|r\|^2\{\gamma-C(\vartheta-\theta)^2\}\\
 &\quad+\mu\|s\|^2\{\gamma-(1-\varphi)(2+\gamma-c_*\varphi)\}+o(1)\\
 &\le\gamma(\|r\|^2+\mu\|s\|^2)+o(1),
\end{align*}
since \(c_*<2+\gamma\). If it holds on the right, split
\(\Lambda FH\le\Lambda^2F^2/(4\mu j_0')+\mu j_0'H^2\),
which exchanges the scalar bounds. Both alternatives contradict
Lemma~\ref{l:master} and \(d>\gamma\).
\end{proof}

\subsection{Counting the original and additional dimensions}
There is a fixed \(\delta>0\) such that eventually
\begin{equation}\label{e:joint}
 L_A^*L_A+L_B^*L_B\ge2\delta I_m .
\end{equation}
Otherwise both images tend to zero on some unit vectors \(x\).
The vector \((I+T)\bh_x\) is bounded by \eqref{e:corr}, so
\[
 \ip{\bh_x}{T\bh_x}
 =\ip{(I-V)\bh_x}{(I+T)\bh_x}=o(1).
\]
Since \(T\bh_x=X^*a_x+O(\eps)\), this forces
\(\sigma_A[x]=o(1)\) by \eqref{e:sigmacontrol}. In the same
way \(\sigma_B[x]=o(1)\), a contradiction.

Take any subspaces \(\mathcal H,\mathcal G\subset\C^m\) on
which \(L_A,L_B\), respectively, are bounded below uniformly.
Define
\[
 R_0=[a|_{\mathcal H},-g_r],\qquad
 L_0=[-b|_{\mathcal G},h'_s]
\]
on \(\mathcal H\oplus\calL,\mathcal G\oplus\calL\), respectively.
Then, in operator norm,
\begin{equation}\label{e:tests}
 J^*R_0=[L_A|_{\mathcal H},\widetilde K]+O(\eps),\qquad
 JL_0=[L_B|_{\mathcal G},\widetilde N]+O(\eps).
\end{equation}
Indeed \(Ua=(I-U)e=O(\eps),\ Vb=(I-V)f=O(\eps)\).
Using \eqref{e:corr} in \eqref{e:rank} yields
\(J^*a=VX^*a+O(\eps)=(I-V)\bh+O(\eps)\) and
\(-Jb=(I-U)\bg+O(\eps)\).
The two other columns follow from
\(Ug_r=g_r+O(\eps),\ Vh'_s=h'_s+O(\eps)\).

Both maps in \eqref{e:tests} are uniformly bounded below.
For instance, if \(L_A x+\widetilde K y\to0\) on unit pairs
in \(\mathcal H\oplus\calL\), then \(\|y\|\to0\) would imply
\(x\to0\). Along a subsequence with \(\|y\|\) bounded below,
\(y/\|y\|\) and \(-x/\|y\|\) contradict Lemma~\ref{l:sep}.
The same argument works for \(JL_0\).

We also have \(R_0^*JL_0=o(1)\). In fact \(a^*Jb=O(\eps)\)
by \(Ua,Vb=O(\eps)\) and \eqref{e:rank}. Next
\(g_r^*Jb=-g_r^*(I-U)g+O(\eps)=O(\eps)\) and
\(a^*Jh'_s=(h')^*(I-V)h'_s+O(\eps)=O(\eps)\).
Finally \(g_r^*Jh'_s=g_r^*(I-U)Pe_s+O(\eps)=O(\eps)\).
Each estimate permits different unit vectors in the two
factors. It follows that
\[
 [R_0,JL_0]^*J[J^*R_0,L_0]
  =\begin{pmatrix}
      (J^*R_0)^*J^*R_0 & o(1)\\
       * &(JL_0)^*JL_0
    \end{pmatrix}.
\]
The starred block is bounded. Removing the top right error
leaves a triangular matrix with uniformly bounded inverse.
Thus the displayed matrix is eventually invertible, proving
\begin{equation}\label{e:dim}
 k\ge\rank J\ge\dim\mathcal H+\dim\mathcal G+2l .
\end{equation}
Choose \(\mathcal H\) to be the spectral subspace of
\(L_A^*L_A\) for \([\delta,\infty)\), and
\(\mathcal G=\mathcal H^\perp\). By \eqref{e:joint} both required
lower bounds hold. Consequently \(k\ge m+2(2m-k)\), or
\(3k\ge5m\). This proves the upper bounds of
Theorem~\ref{t:main} by contradiction along arbitrary sequences.

\begin{rem}\label{r:equality}
At \(3k=5m\) the argument still restricts any sequence with
\(d>\gamma\). For fixed \(0<\beta\le\delta\), let \(p_A,p_B\)
count squared singular values of \(L_A,L_B\) at least \(\beta\).
Their two right singular subspaces can serve independently in
\eqref{e:dim}, even if they intersect. Thus
\(m\le p_A+p_B\le3k-4m=m\), where the first inequality uses
\eqref{e:joint}. Comparing the thresholds \(\beta\) and
\(\delta\) shows that neither squared spectrum can meet
\([\beta,\delta)\) eventually. This condition leaves the
coefficient at \(3k=5m\) undetermined.
\end{rem}

\section{The first lower bound}\label{s:small}
For the constructions it is useful to write
\(h_0=1-\lambda a_0+\Gamma t^2\). We aim for strict inequalities
at each fixed \(\Gamma\) below the desired coefficient.
We shall use the following elementary limit repeatedly. If
\(D_N=ND_1+D_2\) with \(\rank D_1=q\), then \(q\) singular
values diverge and the remaining ones tend to the singular
values of the compression of \(D_2\) from \(\ker D_1\) to
\(\ker D_1^*\). Indeed, use singular vector bases for \(D_1\).
The first block has inverse \(O(N^{-1})\), so left and right
triangular factors \(I+O(N^{-1})\) eliminate the other blocks
in its row and column. They change singular values by
multiplicative factors \(1+O(N^{-1})\). The final block changes
by \(O(N^{-1})\).

For the first example set
\[
 \xi_0=\rho\eps^2,\qquad b=\eta\eps,\qquad
 a=4\eps^3,\qquad \beta=u(1-\xi_0)^2/\eps,\qquad l_0=1/\sqrt2 .
\]
Take
\[
 A=N\oplus A_0,\quad A_0=\begin{pmatrix}a&\xi_0\\\xi_0&b\end{pmatrix},
 \quad B=\begin{pmatrix}\beta&-\sqrt2(1-\xi_0)\\
                         -\sqrt2(1-\xi_0)&b\end{pmatrix},
 \quad X=\begin{pmatrix}l_0&0\\l_0&0\\0&1\end{pmatrix}.
\]
Both small positive matrices have rank one and \(X^*X=I\).
Let \(L=\diag(\sqrt2,1)\). The bottom two rows of \(DL\) are
\[
 D'=(A_0L^{-1}-L^{-1}B)L
   =\begin{pmatrix}a-\beta&1\\2-\xi_0&0\end{pmatrix}.
\]
Thus \(s_2(D)\to1\) as \(N\to\infty\) at fixed \(\eps,c\).
Divide both positive matrices in every finite example by the
actual \(s_2(D)\). This leaves the limiting output singular
values unchanged, since after phase removal the first row
uses \(N/\sqrt{\calR(N)}\to1/t\) and the other entries are
continuous in the scaling factor.

In the limit, \(s_2(Y_z)>h_0\) follows by congruence from
\[
 \diag(1/t^2,0)+D'^*\calR(A_0)^{-1}D'-h_0^2 L\calR(B)L>0.
\]
For the expansion write \(v=c^2,\ C_\eps=\lambda-\Gamma\eps^2\),
\(M=a+b,\ p=v(2\eps^3+\eps^6 M),\ Z=1+pM\).
Then \(Z\calR(A_0)^{-1}=ZI-pA_0\), and
\(\calR(B)=I+v(2\eps^3+\eps^6(\beta+b))B\).
Denote the displayed matrix multiplied by \(Z\) by \(F_0\).
Direct multiplication gives
\begin{align*}
 f&=v\eps^6(F_0)_{11}=1+O(\eps^4),\\
 g&=(F_0)_{22}/(2v\eps^4)=C_\eps-u^2-5\eps^2+O(\eps^4),\\
 w^2/2&=\eps^2(F_0)_{12}^2/2=u^2/2-8\eps^2+O(\eps^4).
\end{align*}
Here \(f,g\) and \(w=\eps(F_0)_{12}\) are polynomials in
\(\eps,v,C_\eps\) after cancellation, so the errors are
uniform even as \(v\downarrow0\). Hence
\(fg-w^2/2=(3-\Gamma)\eps^2+O(\eps^4)>0\)
for \(\Gamma<3\). We may now choose a sufficiently large finite
\(N\). Take \(m\) copies of the normalized block and \(k-m\)
scalar triples \((A,B,X)=(N',0,1)\), with \(N'\) large.
Each scalar output tends to \(1/t\), and exactly \(k\) input
values exceed one. This proves the uniform lower bound with
coefficient three.

\section{A six-dimensional family}\label{s:six}
To make the fourth and fifth input directions contribute
together, we construct \(D_N\) with three diverging singular
values and a limiting compression with two singular values
equal to one. The contraction has two entries involving a
rotation parameter \(\sigma\) at order \(\eps\). This parameter
affects the coefficient of \(t^2\).

\subsection{Parameters and entries}
In the lower construction we use local real variables
\(s,d,p,n,\tau_0,\omega,b,R,y,\widehat b,x_0,z_0,c_2,j_0,\sigma\).
In particular \(d\) is now a matrix parameter. Impose
\begin{equation}\label{e:strict}
 0<s,p<1,\quad d,n>0,\qquad
 W'=1-p^2-\frac{d^2}{1-s^2}>0,\qquad 0<d(\tau_0 n-\omega)<1.
\end{equation}
Take \(\delta>0\) and a sufficiently large fixed
\(\kappa_0>0\). Set
\begin{align*}
 l&=1/\sqrt2,\qquad r=1-\kappa_0\eps^2,\qquad
 \ell=l(1-h_1\eps^2/2),\qquad l'=l(1-h_2\eps^2/2),\\
 c_1&=-\eta(1-s^2)(1+c_2),\qquad j=\eta s d(1+c_2),\\
 h_1&=\rho(1-s^2)(1+c_2)^2/2+\delta,\qquad h_2=\sigma^2+\delta,\\
 a&=\eta+db/s,\qquad L=\eta+\tau_0\omega-\omega^2/n-\sigma,\\
 H&=sR+\widehat b-b\omega/n+\eta(\tau_0 n-\omega)j_0,\qquad D'=R-\eta d y .
\end{align*}
We require \(a,L>0\). Define
\begin{align*}
 x&=\eta s a+x_0,\quad \alpha'=x^2/a+\delta,\quad
 \zeta=\eta L-y\omega/n+z_0,\quad C'=xD'/a,\\
 J'&=by/n+\eta j_0 y-H(\eta+z_0/L),\qquad
 F'=(\eta L+z_0)^2/L+y^2/n+\delta,\\
 uV'&=(D')^2/a+\delta-2\eta(\zeta+\eta\sigma-h_2/2),\\
 uv_0&=b^2/n+H^2/L+\delta-2\eta(sx-c_1\eta-j_0b-h_1/2),\\
 v'&=v_0+2n(j_0-j)^2 .
\end{align*}
Let \(A_N=NI_2\oplus A_0,\ B_N=N\oplus B_0\).
Denote the low coordinate bases by \(e_1,\ldots,e_4\) and
\(f_1,\ldots,f_5\), respectively. Put
\begin{equation}\label{e:X}
\begin{gathered}
 X=\begin{pmatrix}0_{2\times1}&T\\ U&S\end{pmatrix},\quad
 U=l e_4,\qquad T=\begin{pmatrix}0&\ell&0&0&0\\0&0&0&\eps\tau_0 p&p\end{pmatrix},\\
 S=\begin{pmatrix}
 \eps c_1&\ell&0&0&\eps j\\
 s&0&0&0&d\\
 0&l\widehat b\eps^2&\eps\sigma&r&0\\
 0&0&l'&-l\eps\sigma&0
 \end{pmatrix}.
\end{gathered}
\end{equation}
Use real symmetric matrices with entries \(A_{ij},B_{ij}\)
given by
\[
 A_0=\begin{pmatrix}
 \alpha'\eps^3&x\eps^2&C'\eps^3&0\\
 *&a\eps-c_1x\eps^3/s&R\eps^2&A_{24}\\
 *&*&\eta\eps&A_{34}\\
 *&*&*&u/\eps+V'\eps
 \end{pmatrix},
\]
\[
 B_0=\begin{pmatrix}
 \eta\eps&B_{12}&J'\eps^3&B_{14}&b\eps\\
 *&u/\eps+v'\eps&B_{23}&B_{24}&(j_0-j)n/l\\
 *&*&F'\eps^3&-\zeta\eps^2&y\eps\\
 *&*&*&B_{44}&\omega\\
 *&*&*&*&n/\eps
 \end{pmatrix}.
\]
Writing \(\widehat B_i=B_{i4}-\eps\tau_0 B_{i5}\), determine the
seven unspecified entries successively.
\begin{equation}\label{e:entry}
\begin{aligned}
 \ell B_{12}&=\eps c_1(A_{11}-B_{11})+s A_{12}-\eps j B_{15}-1,\\
 rB_{14}&=sA_{23}+\eps c_1 A_{13}-l\widehat b\eps^2 B_{12}-\eps\sigma B_{13},\\
 l'A_{24}&=sB_{13}+dB_{35}-\eps\sigma A_{23},\\
 \ell B_{23}&=\eps(\sigma A_{13}-c_1B_{13}-jB_{35}),\\
 l'A_{34}&=1+rB_{34}+l\widehat b\eps^2 B_{23}+\eps\sigma(B_{33}-A_{33}),\\
 \ell\widehat B_2&=rA_{13}-\eps\tau_0(\eps j A_{11}+d A_{12})
              -\eps c_1\widehat B_1-\eps j\widehat B_5,\\
 rB_{44}&=rA_{33}+\eps\tau_0(r\omega-d A_{23}-\eps j A_{13})\\
 &\quad-l\eps\sigma A_{34}-\eps\sigma\widehat B_3-l\widehat b\eps^2\widehat B_2 .
\end{aligned}
\end{equation}
The purpose of these equations is the exact compression
\begin{equation}\label{e:input}
 P_L^*D_0 P_R=\diag(1,1,j_*),\qquad
 j_*=d(\tau_0 n-\omega)+O(\eps^2),
\end{equation}
where \(D_0=A_0S-SB_0\),
\(P_L=[e_1,e_3,e_2]\), and
\(P_R=[f_1,f_3,f_4-\eps\tau_0 f_5]\).
Indeed, the first five equations in \eqref{e:entry} give the
entries \((1,1),(2,1),(3,2),(1,2),(2,2)\) of the compression.
The last two give \((1,3),(2,3)\). The entry \((3,1)\)
vanishes by \(a=\eta+db/s\) and the correction in \(A_{22}\).
For the last entry the term \(-d\widehat B_5\) equals
\(d(\tau_0n-\omega)\). The remaining terms are \(O(\eps^2)\).

\subsection{Contractivity and positivity}
Let \(f_0\) be the high right coordinate. Transform \(I-X^*X\)
by congruence with columns
\[
 f_1,\quad f_5,\quad l(f_0-f_3),\quad
 f_2/\eps,\quad f_4/\eps,\quad l(f_0+f_3)/\eps .
\]
Its first block tends to
\(\left(\begin{smallmatrix}
1-s^2&-sd&0\\-sd&1-d^2-p^2&0\\0&0&1
\end{smallmatrix}\right)>0\)
by \eqref{e:strict}. The off-diagonal columns tend to
\(-l(c_1,j,0)^t,\ (0,-p^2\tau_0,l\sigma)^t,\ 0\).

For the remaining three coordinates the Schur complement tends to
\[
 \begin{pmatrix}
 \delta&-l\widehat b&0\\
 -l\widehat b&2\kappa_0-\sigma^2-\tau_0^2p^2(W'+p^2)/W'&0\\
 0&0&\delta/2
 \end{pmatrix}.
\]
Choose \(\kappa_0\) so that the middle entry exceeds
\(l^2\widehat b^2/\delta\). Then \(X\) is a contraction for all
sufficiently small \(\eps\).

For \(A_0\) eliminate coordinate four. For \(B_0\) eliminate
coordinates two and five, whose block multiplied by \(\eps\)
tends to \(\diag(u,n)>0\). Transform the two Schur complements
by congruence with the respective diagonal matrices
\[
 \diag(\eps^{-3/2},\eps^{-1/2},\eps^{-3/2}),\qquad
 \diag(\eps^{-3/2},\eps^{-3/2},\eps^{-1/2}).
\]
With \(L_1=\eta L+z_0\), substitution of \eqref{e:entry} gives
\[
 \begin{pmatrix}
 \alpha'&x&C'\\ x&a&D'\\ C'&D'&(D')^2/a+\delta
 \end{pmatrix},
 \qquad
 \begin{pmatrix}
 H^2/L+\delta&-L_1H/L&H\\
 -L_1H/L&L_1^2/L+\delta&-L_1\\ H&-L_1&L
 \end{pmatrix}.
\]
For example \(A_{24}=\sqrt2\,d y\eps+O(\eps^3)\) and
\(A_{34}=\sqrt2\{1+(-\zeta-\eta\sigma+h_2/2)\eps^2\}
+O(\eps^4)\). The surviving third diagonal coefficient on the
left is \(4(\zeta+\eta\sigma-h_2/2)/u+2V'/u^2\).
On the right the first diagonal coefficient is
\(4(sx-c_1\eta-j_0 b-h_1/2)/u+2v_0/u^2-b^2/n\).
These yield the stated limits since \(2/u=\eta\) and
\(2/u^2=u\). Eliminating the middle coordinate of the first
limit and the last of the second leaves \(\delta I_2\) in
each case. Thus \(A_0,B_0\) are positive definite for small
\(\eps\).

\subsection{The limiting input and output}
Fix \(\eps,c\) and let \(N\to\infty\) in
\[
 D_N=A_NX-XB_N=
 \begin{pmatrix}
 0&T(NI-B_0)\\ (A_0-NI)U&D_0
 \end{pmatrix}.
\]
The leading coefficient has rank three. Its left and right
kernels are spanned by the columns of \(P_L,P_R\) in the low
coordinates. By Section~\ref{s:small} and \eqref{e:input}, the
three bounded singular values tend to
\(1,1,|j_*|/\sqrt{1+\eps^2\tau_0^2}\), with the last strictly
below one for small \(\eps\). Again divide \(A_N,B_N\) by
the actual \(s_4(D_N)\). Since it tends to one, this leaves
the limiting output unchanged.

Write \(\calR_A=\calR(A_0),\ \calR_B=\calR(B_0)\).
After phase removal the limiting output is
\[
 \diag(I_2,\calR_A^{-1/2})
 \begin{pmatrix}0&T/t\\-U/t&D_0\end{pmatrix}
 \diag(1,\calR_B^{-1/2}).
\]
Shift its Hermitian dilation by \(-h_0 I\) and move the
weights to the diagonal by congruence. Eliminating the three
high coordinates, with block \(-h_0 I_3\), leaves the same
positive index for
\begin{equation}\label{e:pencil}
 \mathcal M=
 \begin{pmatrix}-h_0\calR_A&D_0\\D_0^*&-h_0\calR_B\end{pmatrix}
 +\frac1{h_0t^2}\diag(UU^*,T^*T).
\end{equation}
We seek five positive directions of this form.

\section{The two remaining directions}\label{s:five}
Set \(I_L=[e_4],\ I_R=[f_2,f_5],\ E_L=[e_1,e_3],\ E_R=[f_1,f_3]\).
Compress \eqref{e:pencil} to the three separate columns
from \(I_L,I_R\) followed by the two paired columns
\(\binom{E_L}{E_R}\). Write
\begin{align*}
 K_0&=\diag(l,\ell,p),& V_1'&=V'-u h_2/2+2\sigma,\\
 v_1'&=v_0+2n j_0(j_0-j)-2c_1,&
 w_1&=2j\omega-2n\tau_0 j_0-u\widehat b .
\end{align*}
The first block is \(K_0^2/(h_0t^2)+O(1)\) since
\(I_L^*D_0 I_R=O(1)\). The off-diagonal block is
\(K_0 M+O(c^2\eps^2)\), where
\begin{equation}\label{e:M}
 M=K_0^{-1}\binom{I_L^*D_0E_R}{I_R^*D_0^*E_L}
  =\begin{pmatrix}
   2sdy\eps&u/\eps+V_1'\eps\\
   -u/\eps-v_1'\eps&w_1\eps\\
   -n j_0/p&-\omega/p
  \end{pmatrix}+O(\eps^2).
\end{equation}
For the last block, \(E_L^*D_0E_R=I_2\) and
\begin{align*}
 E_L^*A_0 E_L+E_R^*B_0 E_R
 &=\eta\eps I_2+\eps^3\begin{pmatrix}\alpha'&C'+J'\\ C'+J'&F'\end{pmatrix},\\
 E_L^*A_0^2 E_L+E_R^*B_0^2 E_R&=2I_2+o(1).
\end{align*}
These expansions follow by multiplying the matrices in
Section~\ref{s:six}. The inverse of the positive first block is
\(h_0t^2(K_0^{-2}+O(t^2))\). As \(\|M\|=O(\eps^{-1})\),
elimination subtracts \(t^2(M^*M+o(1))\) from the last block.
The errors are uniform in \(0<c\le1\) since
\(\|\calR_A-I\|+\|\calR_B-I\|=O(c^2\eps^2)\),
\(a_0^2/t^2=c^2\eps^2\) and \((1-h_0)/\eps^2=O(c^2\eps^2)\).

The leading term of \(M^*M\) is \(\eta\eps^{-2}I_2\).
The coefficient of \(a_0\) in the Schur complement is therefore
\(2\lambda-2\eta-\eta=0\). Dividing it by \(2t^2\) gives
\begin{equation}\label{e:goal}
 \begin{pmatrix}3+g_1&-\chi\\-\chi&3+g_2\end{pmatrix}
                 -\Gamma I_2+o(1),
\end{equation}
where the constant terms of the product in \eqref{e:M} give
\begin{align}
 g_1&=-\alpha'-4-u v_1'-(n j_0/p)^2/2,\notag\\
 g_2&=-F'-4-u V_1'-\omega^2/(2p^2),\label{e:gains}\\
 \chi&=C'+J'+u s d y-u w_1/2+n j_0\omega/(2p^2).\notag
\end{align}
Thus it suffices to make the smaller eigenvalue of the
constant matrix in \eqref{e:goal} positive.

\subsection{Passage to boundary parameters}
We evaluate the continuous coefficients \eqref{e:gains} at
\begin{equation}\label{e:boundary}
 0<s<1,\quad 2d^2=1-s^2,\quad d>0,\quad
 p=1/\sqrt2,\quad \tau_0=(1/d+\omega)/n,\quad \delta=0 .
\end{equation}
These boundary values specify the coefficients only.
To get admissible matrices approach \(p,\tau_0\) from below
and \(\delta\) from above, keeping \(a,L>0\).
The choice of \(\kappa_0\) does not enter \eqref{e:gains}.

Let \(Y=y+\eta\omega\). At \eqref{e:boundary} we have
\(L=\eta+\omega/(nd)-\sigma\). Use \(D',H\) in place of
\(R,\widehat b\), so \(R=D'+\eta d y\) and
\(\widehat b=H-sR+b\omega/n-\eta j_0/d\).

Substitution into \eqref{e:gains} and reduction by \(u^3=2\)
give the following three coefficients on the boundary.
\begin{equation}\label{e:lowercoeff}
\begin{aligned}
 g_1={}&-2(1-s^2)(1+c_2^2)+\rho s d b-b^2/n-H^2/L-x_0^2/a\\
 &-2\eta b j_0-2u n j_0^2+4n s d(1+c_2)j_0-n^2j_0^2,\\
 g_2={}&\rho\tau_0\omega-\omega^2-(D')^2/a-Y^2/n-z_0^2/L
             -\eta\sigma^2/2,\\
 \chi={}&b(Y-\eta\omega/2)/n+\eta(sD'-H)/2+x_0D'/a-Hz_0/L\\
 &-2s d(1+c_2)\omega+\{(n-u)\omega+\eta Y\}j_0 .
\end{aligned}
\end{equation}

\section{Matching the algebraic point}\label{s:match}
We now exhibit admissible limiting coefficients
\(g_1=g_2=\gamma,\ \chi=0\). We use stationarity in the
underlying matrix entries as well as in the two scalar weights.
Recall \(\mu,\xi,\theta,h\) and the quantities in \eqref{e:dualdef}.
In this section \(n\) is initially free. Set
\[
 s=\sqrt\theta,\quad d=\sqrt{(1-\theta)/2},\quad w=hs,\qquad
 M=\mu w^2,\quad Z=\xi w,\quad P_0=1-s^2=2d^2 .
\]
For fixed \(\mu,\xi,\theta,h\) consider the scalar function
\[
 \mathcal P=g_1+M g_2+2Z\chi .
\]
We find a stationary choice of its internal variables. Only the
first derivatives at this choice are needed.

\subsection{The first four variables and the rotation}
In \eqref{e:lowercoeff} the terms in \(x_0,D',H,z_0\) are
\[
 -\frac{x_0^2+M(D')^2-2Zx_0D'}a+\eta Z sD'
 -\frac{H^2+M z_0^2+2ZHz_0}L-\eta ZH .
\]
Since \(M>Z^2\), the two maxima sum to \(W(s^2a+ML)\).
They occur at
\begin{equation}\label{e:opt1}
 D'=\frac{\eta Zsa}{2(M-Z^2)},\quad x_0=ZD',\qquad
 H=-\frac{\eta ZML}{2(M-Z^2)},\quad z_0=-ZH/M.
\end{equation}
The remaining dependence on \(\sigma\) is
\(-M\eta\sigma^2/2-WM\sigma\).
Taking \(\sigma=-W/\eta\) gains \(MW^2/(2\eta)\) over the
choice \(\sigma=0\). This accounts for the two terms of order
\(\eps\sigma\) in \eqref{e:X}.

\subsection{Four more squares}
Use coordinates
\[
 \Omega=w\omega,\qquad v=n j_0-\xi\Omega,\qquad
 Y'=wY,\qquad B'=b+\eta n j_0 .
\]
The \(c_2\) terms are \(-2P_0 c_2^2+4s d v c_2\).
Set \(c_2=s d v/P_0\), gaining \(s^2v^2\).
After these substitutions, \eqref{e:lowercoeff} gives
\begin{align*}
 \mathcal P={}&-2P_0+c_0M+W\eta s^2+\Lambda s d B'
  -\eta\Lambda s d\xi\Omega-P_0v^2-W\eta s d v\\
 &+\frac{-(B')^2-\mu(Y')^2+2\xi B'Y'-\eta\xi B'\Omega}{n}\\
 &+\frac{\mu\Lambda w\Omega}{nd}+\frac{\mu\rho\Omega^2}{n}
        -(\mu-\xi^2)\Omega^2 .
\end{align*}
For instance \(-(B')^2/n\) comes from
\(-b^2/n-2\eta b j_0-2u n j_0^2\). Complete in \(v,Y',B'\)
successively, choosing
\begin{equation}\label{e:opt2}
 v=-\frac{W\eta s d}{2P_0},\qquad Y'=\frac{\xi B'}{\mu},\qquad
 B'=\frac{n\Lambda s d-\eta\xi\Omega}{2\alpha}.
\end{equation}
The first square contributes \(W^2\eta^2s^2/8\).
The last contributes \(\mu W\Omega^2/n\) to the pure
\(\Omega^2\) term. Thus, with
\(K_*=\eta\Lambda\xi+2b_*=A_*+\Lambda-4B_*g_0\), the reduced
expression is
\begin{equation}\label{e:reduced}
\begin{split}
 \mathcal P_*={}&-2P_0+c_0(s^2+M)+\frac{A_*}{\mu}s^2d^2n
                 -K_*s d\Omega\\
 &+\frac{\mu\Lambda}{n}(\Omega^2+w\Omega/d)-2B_*\Omega^2 .
\end{split}
\end{equation}

\subsection{The remaining two derivatives}
For every nearby choice of \(\mu,\xi,\theta,h\) take
\begin{equation}\label{e:opt3}
 n=\mu g_0,\qquad \Omega=g_0 s d .
\end{equation}
Substitution gives the identity
\begin{equation}\label{e:envelope}
 \mathcal P_*=-2P_0+c_0(s^2+M)+\Lambda s w+2B_*g_0^2s^2d^2
             =\calD+\gamma(1+M).
\end{equation}
We must also check the two partial derivatives of
\eqref{e:reduced} before imposing \eqref{e:opt3}. At that
choice they are
\begin{align*}
 \partial_n\mathcal P_*&=\frac{s^2d^2}{\mu}
 \left(A_*-\Lambda-\frac{\Lambda h}{g_0d^2}\right),\\
 \partial_\Omega\mathcal P_*&=-s d
 \left(A_*-\Lambda-\frac{\Lambda h}{g_0d^2}\right).
\end{align*}
Both vanish at the algebraic point by \eqref{e:scale}.
The preceding changes of variables are invertible at fixed
external parameters, and each completed square is stationary
in its eliminated variable. Thus every partial derivative in
the original internal variables
\(b,R,y,\widehat b,x_0,z_0,c_2,j_0,\sigma,n,\omega\)
vanishes there, with \eqref{e:boundary} already imposed.

For the domain check, recover \(\omega=\Omega/w\) from
\eqref{e:opt3}, then \(v,B',Y'\) from \eqref{e:opt2}. Use
\[
 j_0=(v+\xi\Omega)/n,\quad c_2=s d v/P_0,\qquad
 b=B'-\eta n j_0,\quad y=Y'/w-\eta\omega .
\]
With \(\sigma=-W/\eta\) compute \(a,L\), then use
\eqref{e:opt1} to recover \(R,\widehat b\). Evaluation on the
box in Section~\ref{s:root} gives
\[
 \begin{array}{lll}
 0.92964<s<0.92965&0.26053<d<0.26054&0.27643<w<0.27644\\
 2.24489<a<2.24490&1.94012<L<1.94013&0.72666<\omega<0.72667 .
 \end{array}
\]
Also \(-0.00750<\sigma<-0.00749\). All denominators stay
nonzero in a neighborhood of the point.

Keep \(\theta,h\) fixed, hence also \(s,d,w\). Differentiate
\eqref{e:envelope} with respect to \(\mu,\xi\) along the smooth
choices of internal parameters just described. In their original
coordinates \(g_1,g_2,\chi\) depend on \(\mu,\xi\) only through
those choices. Stationarity cancels every chain rule term from
the internal coordinates in \(\mathcal P\). Thus
\[
 0=\calD_\mu=w^2(g_2-\gamma),\qquad
 0=\calD_\xi=2w\chi.
\]
Since \(w>0\), we obtain \(g_2=\gamma,\ \chi=0\).
Now \(\calD=0\) gives \(g_1=\gamma\). This proves the required
matrix identity in \eqref{e:goal}.

\section{From the six-dimensional family to larger indices}\label{s:padding}
Fix \(\Gamma<3+\gamma\). At the boundary point the constant
part of \eqref{e:goal} is \((3+\gamma-\Gamma)I_2>0\).
First perturb to fixed strict parameters as described after
\eqref{e:boundary}, preserving this positivity. Choose
\(\kappa_0\) for those parameters. For all sufficiently small
\(\eps\) and every \(0<c\le1\), the limiting pencil as
\(N\to\infty\) has five positive directions by
\eqref{e:goal}. For each such \(\eps,c\) choose a sufficiently
large finite \(N\). The normalization by \(s_4(D_N)\) then gives
exactly three input values above one, the fourth equal to one
and at least five outputs strictly above \(h_0\).

\subsection{An odd extra direction}
For odd \(m\) we need one further block, with two large inputs
and three large outputs. Take \(l=1/\sqrt2\),
\[
 A=B=\begin{pmatrix}\eps/2&l&0\\ l&1/\eps&0\\0&0&N\end{pmatrix},
 \qquad
 X=\begin{pmatrix}0&-l&0\\ l&0&-l\\0&l&0\end{pmatrix}.
\]
Then \(A\ge0\), \(\|X\|=1\), two input values diverge, and
the third tends to one by compression to the first coordinate.
Again normalize by the actual third singular value.
Put \(M=\eps/2+1/\eps\). Diagonalize the leading two-by-two
block, with eigenvalues \(0,M\). In this basis the limiting
phase-removed output is symmetric with zero diagonal. Its three
off-diagonal entries have squared moduli
\[
 U_1=\frac{M^2}{2\calR(M)},\qquad U_2=\frac{\eps}{4Mt^2},
 \qquad U_3=\frac{1}{2\eps Mt^2\calR(M)} .
\]
Indeed the skew block of \(X\) has unchanged off-diagonal
modulus \(l\) under the orthogonal change of basis, and the
squared projections of the second basis vector onto the two
eigenspaces are \(\eps/(2M)\) and \(1/(\eps M)\).

With \(S_1=U_1+U_2+U_3\), the characteristic polynomial gives
the smallest singular value as the root in
\(0<y\le\sqrt{S_1/3}\) of
\(y(S_1-y^2)=2\sqrt{U_1U_2U_3}\).
Indeed the two eigenvalues of like sign have magnitudes summing
to the magnitude of the third. Multiplication by
\(2t^2\calR(M)\) gives
\[
 y\{1+ct\eps+t^2[(\eps/2)M+M^2-2y^2\calR(M)]\}=1 .
\]
On \(1/2\le y\le3/2\) the left side is
\(y(1+2a_0+O(t^2))\) and its derivative tends to one uniformly.
Since \(S_1\to\infty\) and \(a_0^2=o(t^2)\), the small root is
\(1-2a_0+O(t^2)>h_0\) for small \(\eps\) because \(2<\lambda\).
Strictness allows finite \(N\).

\subsection{Direct sums}
For \(m=2j\) take \(j\) normalized six-dimensional blocks.
For \(m=2j+1\) add the preceding three-dimensional block.
In either case exactly \(k_0=\lceil3m/2\rceil\) input values
exceed one, \(s_{k_0+1}(D)=1\), and at least \(k_0+m\)
output values exceed \(h_0\). If \(k>k_0\) add \(k-k_0\)
large scalar triples as in Section~\ref{s:small}.
The allowed upper bound on \(\eps\) depends on \(\Gamma\)
and is independent of the number of copies. Letting \(\Gamma\)
approach \(3+\gamma\) from below proves the lower bound in
the second range.

\section{The strict increase at five thirds}\label{s:jump}
The dimension bound in \eqref{e:dim} is attained at the
next change. We will use the value \(s_6(D)=1\) and retain
eight singular values above the threshold. Three input directions
must be paired at once. Two of them share a column with the
third. The norm constraint on this column will be checked
jointly. All matrices in the construction are real. The
parameter \(z\) may still be complex.

\subsection{Fixed data}
The notation in this section is local, except for the scales
in \eqref{e:scales} and the polynomial \(\calR\).
All decimals in the following table are rational numbers.
\[
\begin{array}{lr@{\qquad}lr@{\qquad}lr@{\qquad}lr}
\toprule
s&0.93100204&p&0.95900303&r&0.70710658&d&0.25810350\\
f&0.20039063&n&8.08599544&\nu&7.10707985&\omega&0.53083163\\
w_1&0.01628471&w_2&0.78477980&c_*&0.75785208&s_*&0.65242533\\
q_1&-0.15817494&b_1&2.39703924&b_L&1.64651641&c_R&-0.03243304\\
c_L&-0.06013106&j_1&0.00248566&j_2&-0.00863391&J_L&-0.00582709\\
y&-0.52911621&y_1&0.13692082&y_2&0.98915900&x_1&0.01280572\\
x_2&-0.00899544&x_3&-0.02897894&x_4&0.02048669&Z_0&0.03383648\\
r_1&-0.01783373&r_2&0.01507576&h_1&0.01115219&h_2&-0.03741220\\
\bottomrule
\end{array}
\]
Put \(l=1/\sqrt2,\ \delta=10^{-7},\ \kappa=10^{10}\).
Use \(I=I_2\) in the two-dimensional formulas and put
\begin{align*}
 S&=\diag(s,1),\quad D_1=(d,0)^t,\quad W=(w_1,w_2)^t,\quad
 Y=(y_1,y_2)^t,\quad X_0=\begin{pmatrix}x_1&x_2\\x_3&x_4\end{pmatrix},\\
 R&=(r_1,r_2)^t,\quad b_0=(h_1,h_2)^t,\quad J_R=(j_1,j_2)^t,\quad
 q_L=(q_1,s_*/f)^t,\\
 q&=(c_*+f q_1)/d,\quad v=(W+q_L)/\nu,\quad
 \tau=(\omega+q)/n,\quad b=(b_1,(v_2 w_1-v_1 w_2)/d)^t .
\end{align*}
In particular \(qD_1-fq_L=(c_*,-s_*)^t\) and
\(c_*^2+s_*^2=0.9999985863859353<1\). Define
\begin{align*}
 j_R&=\eta(1+c_R)S D_1,\qquad j_L=-\eta p f(1+c_L),\\
 G&=\eta I+D_1 b^t S^{-1}+vW^t-WW^t/\nu,\quad
 L=\eta+f b_L/p+\omega\tau-\omega^2/n,\\
 P_A&=R-W b_L/\nu-\eta(D_1y+J_Lq_L),\\
 P_B&=(SR+b_0)/p-b\omega/n+\eta(fY+J_R q),\\
 X_A&=\eta SG+X_0,\quad X_B=-\eta p L-Z_0,\quad
 x=X_A+YW^t/\nu,\quad z_0=X_B+y\omega/n .
\end{align*}
The second component of \(b\) makes \(G\) symmetric.
Substitution gives \(G>1.93 I,\ L>2.11\), using diagonal
dominance for \(G\). Set
\begin{align*}
 \alpha&=YY^t/\nu+X_A G^{-1}X_A^t+\delta I,\qquad
 F=y^2/n+X_B^2/L+\delta,\\
 C_A&=X_A G^{-1}P_A+Y b_L/\nu-\eta(J_L-j_L)Y,\\
 C_B&=P_B X_B/L+b y/n-\eta(j_LY-J_R y).
\end{align*}
Write \(\operatorname{sym} Z=(Z+Z^t)/2\) and put
\begin{align*}
 C_R&=-\eta(I-S^2)(1+c_R),& C_L&=\eta(1-p^2)(1+c_L),\\
 H_R&=\rho(I-S^2)(1+c_R)^2/2+\delta I,&
 H_L&=\rho(1-p^2)(1+c_L)^2/2+\delta,\\
 L_R&=l(I-H_R\eps^2/2),&
 L_L&=l(1-H_L\eps^2/2).
\end{align*}
Define the symmetric \(V_R\) and scalar \(V_L\) by
\begin{align*}
 uV_R={}&P_B P_B^t/L+bb^t/n+\delta I+2u n(J_R-j_R)(J_R-j_R)^t\\
 &-2\eta\{\operatorname{sym}(xS-J_R b^t)-\eta C_R-H_R/2\},\\
 uV_L={}&P_A^t G^{-1}P_A+b_L^2/\nu+\delta+2u\nu(J_L-j_L)^2\\
 &+2\eta(pz_0-\eta C_L-J_L b_L+H_L/2).
\end{align*}

\subsection{A rectangular block}
Use seven low coordinates on both sides, with block labels
\((E,Z,a,M,N)\) on the left and \((V,H,K,B',h)\) on the
right. The sizes are \(2,2,1,1,1\). A label also denotes the
corresponding columns of the identity matrix. For a large
parameter \(N_0\) take
\[
 A=N_0 I_3\oplus A_0,\qquad B=N_0 I_2\oplus B_0,\qquad
 X=\begin{pmatrix}0_{3\times2}&T\\ U&C\end{pmatrix}.
\]
Thus \(X\) has size \(10\) by \(9\). Let
\(S_\eps=\diag(s,1-\kappa\eps^2)\) and use
\[
 C=\begin{pmatrix}
 \eps C_R&L_R&\eps j_R&0&0\\
 S_\eps&0&D_1&0&0\\
 0&\eps^2 l b_0^t&0&\eps C_L&p\\
 0&0&0&L_L&0\\
 0&0&0&\eps j_L&f
 \end{pmatrix},\qquad
 \begin{aligned}
 T&=\begin{pmatrix}0&L_R&0&0&0\\0&0&r&0&\eps\tau r\end{pmatrix},\\
 U&=[L_L M,\ r(N+\eps Z v)].
 \end{aligned}
\]
Our real symmetric low blocks have the form
\[
 A_0=\begin{pmatrix}
 \eps^3\alpha&\eps^2 x&\eps^3 C_A&0&\eps Y\\
 *&A_{ZZ}&\eps^2 R&A_{ZM}&W\\
 *&*&\eta\eps&A_{aM}&\eps b_L\\
 *&*&*&u/\eps+\eps V_L&\nu(J_L-j_L)/l\\
 *&*&*&*&\nu/\eps
 \end{pmatrix},
\]
\[
 B_0=\begin{pmatrix}
 \eta\eps I&B_{VH}&B_{VK}&\eps^3 C_B&B_{Vh}\\
 *&u I/\eps+\eps V_R&n(J_R-j_R)/l&B_{HB'}&B_{Hh}\\
 *&*&n/\eps&\eps y&\omega\\
 *&*&*&\eps^3 F&\eps^2 z_0\\
 *&*&*&*&B_{hh}
 \end{pmatrix}.
\]
Fix the first component of \(B_{VK}\) equal to \(\eps b_1\).
The remaining eighteen real entries are determined by
\begin{equation}\label{e:exact18}
\begin{gathered}
 P_L=[E,a,Z-\eps Nv^t],\qquad P_R=[V,B',h-\eps\tau K],\\
 D_0=A_0 C-C B_0,\qquad
 P_L^t D_0P_R=\begin{pmatrix}I_3&0\\0&j_*\end{pmatrix},
 \quad j_*\in\R^2\ \text{free}.
\end{gathered}
\end{equation}
Indeed \(P_L,P_R\) have five and four columns, respectively.
The two free entries in the last column leave eighteen equations.

\subsection{An invertible system at zero}
The coefficient matrix of these equations is analytic at
\(\eps=0\), since a variation of \(D_0\) is
\(\Delta A_0 C-C\Delta B_0\). Use the actual second entry
of \(B_{VK}\) as the variable. For variations denoted by dots,
the coefficient map at zero, arranged by rows \(E,a,Z\) and
columns \(V,B',h\), is
\[
 \begin{pmatrix}
 -l\dot B_{HV}&-l\dot B_{HB'}&-l\dot B_{Hh}\\
 -p\dot B_{hV}&l\dot A_{aM}&-p\dot B_{hh}\\
 \dot A_{ZZ}S-D_1\dot B_{KV}&l\dot A_{ZM}&*
 \end{pmatrix}.
\]
The star is omitted from the equations. In the bottom left
block \(\dot A_{ZZ}\) is symmetric and
\(\dot B_{KV}=(0,\beta)\). Its first column determines the
first column of \(\dot A_{ZZ}\) since \(s>0\). Symmetry then
determines the first entry of the second column of
\(\dot A_{ZZ}\), and \(d>0\) determines \(\beta\).
The remaining entries follow directly. Hence the entire
linear system is invertible for small \(\eps\) with bounded
inverse.

Here are explicit approximations to the unknowns. Set
\[
 m_G=(-Wj_L+D_1y+\nu vJ_L)/l,\qquad
 m_h=(Yf-j_R\omega+n\tau J_R)/l .
\]
With a tilde denoting the approximate solution, use
\begin{equation}\label{e:approx18}
\begin{aligned}
 \widetilde B_{VK}&=\eps b,\qquad
 \widetilde A_{ZZ}=\eps(G+WW^t/\nu),\\
 \widetilde B_{HV}&=l^{-1}\{-I+\eps^2(xS-\eta C_R-j_R b^t-H_R/2)\},\\
 \widetilde B_{Vh}&=\eps^2(SR+b_0)/p,\quad
 \widetilde B_{HB'}=\eps^2(Yj_L-j_R y)/l,\\
 \widetilde A_{aM}&=l^{-1}\{1+\eps^2(pz_0-\eta C_L-j_L b_L+H_L/2)\},\\
 \widetilde A_{ZM}&=\eps m_G,\qquad
 \widetilde B_{Hh}=\eps m_h,\qquad
 \widetilde B_{hh}=\eps(L+\omega^2/n).
\end{aligned}
\end{equation}
Substitution into the eighteen equations gives zero coefficients
at orders \(-1,0,1,2\) of the residual. For example the
\(E,V\) block is
\[
 \eps A_{EE}C_R+A_{EZ}S_\eps-\eps C_R B_{VV}
                 -L_R B_{HV}-\eps j_R B_{KV}.
\]
Its constant term is \(I\) and the order-two terms cancel.
In the \(Z,V\) block the coefficient at order one is
\((G+WW^t/\nu)S-\eta S-D_1b^t-vW^tS=0\).
The full coefficient test is recorded in Appendix~\ref{s:checks}.
Therefore the exact entries differ from \eqref{e:approx18}
by \(O(\eps^3)\). The free column satisfies
\[
 j_*=(n\tau-\omega)D_1+f(W-\nu v)+O(\eps)
      =(c_*,-s_*)^t+O(\eps).
\]
In particular \(\|j_*\|<1\) for all sufficiently small \(\eps\).

\subsection{Admissibility of the corrected entries}
Let \(b'_1,b'_2\) be the two high right coordinates. For
\(I_9-X^tX\) use the basis
\[
 V_1,\ K,\ h,\ b'_2,\ l(b'_1-B'),\quad
 H_1/\eps,\ H_2/\eps,\ V_2/\eps,\ l(b'_1+B')/\eps .
\]
The first five columns give the limiting block
\[
 \diag\left(
 \begin{pmatrix}1-s^2&-sd\\-sd&1-d^2-r^2\end{pmatrix},
 \begin{pmatrix}1-p^2-f^2&-fr\\-fr&1-r^2\end{pmatrix},1\right).
\]
It is positive definite since \(R_0=1-r^2-d^2/(1-s^2)>
1.66\cdot10^{-6}\) and \(L_0=1-r^2-f^2/(1-p^2)>2.64\cdot10^{-6}\).
The limiting Schur complement is
\begin{equation}\label{e:jumpgram}
 \diag\left(\delta,\delta,\,
 2\kappa-r^2 v_2^2(1+r^2/L_0),\,\delta\right)>0 .
\end{equation}
In the limit \(V_2/\eps\) couples to the first five columns
only through \(b'_2\), with entry \(-r v_2\), and the inverse
entry there is \(1+r^2/L_0\). The third diagonal in
\eqref{e:jumpgram} exceeds \(10^{10}\). For the last column the
cancellation uses
\[
 \binom{C_L}{j_L}=\eta(1+c_L)
 \left(I-\begin{pmatrix}p&0\\f&r\end{pmatrix}
           \begin{pmatrix}p&f\\0&r\end{pmatrix}\right)\binom10 .
\]
Thus \(X\) is strictly contractive for sufficiently small
\(\eps\).

In \(\eps A_0\) use the order \([E,a,Z\,|\,M,N]\) and in
\(\eps B_0\) use \([V,B',h\,|\,H,K]\). Eliminate the last
blocks, which tend to \(\diag(u,\nu)\) and
\(\diag(u,u,n)\), respectively. On the remaining coordinates
use congruence by the diagonal scaling \(\eps^{-2}\) on the
first three coordinates and \(\eps^{-1}\) on the rest.
With \(Z_A=\binom{X_A}{P_A^t},\ Z_B=\binom{P_B}{X_B}\), the
two limits are
\begin{equation}\label{e:jumpSchur}
 \begin{pmatrix}
 Z_A G^{-1}Z_A^t+\delta I_3& Z_A\\ Z_A^t&G
 \end{pmatrix},\qquad
 \begin{pmatrix}
 Z_B Z_B^t/L+\delta I_3& Z_B\\ Z_B^t&L
 \end{pmatrix}.
\end{equation}
For instance, the \(E,E\) and \(E,Z\) blocks are
\(\alpha-YY^t/\nu\) and \(x-YW^t/\nu\). The \(a,Z\) block
includes the product with \(A_{ZM}\), giving \(P_A^t\).

For the error estimate, write each eliminated block as
\(D_0'+\eps D_1'+\eps^2 D_2'\) and set \(K'=(D_0')^{-1}\).
The inverse through order two is
\[
 K'-\eps K'D_1'K'+
 \eps^2(K'D_1'K'D_1'K'-K'D_2'K').
\]
The scaled off-diagonal blocks are \(O(\eps^{-1})\), so the
omitted inverse terms cost \(O(\eps)\). The corrections to
\eqref{e:approx18} leave both leading three-by-three principal
blocks unchanged. Elsewhere in the retained blocks, their
contribution after scaling is at most \(O(\eps)\).
In the off-diagonal blocks it is \(O(\eps^2)\), again giving
\(O(\eps)\) in the product. Hence \eqref{e:jumpSchur} follows
from \eqref{e:approx18} with the stated inverse expansion.
Both final Schur complements are \(\delta I_3\), proving
positivity of \(A_0,B_0\).

\subsection{Five unbounded inputs and eight output directions}
The coefficient of \(N_0\) in \(D=AX-XB\) has rank five.
The columns of \(P_L,P_R\) in the low coordinates span its
left and right kernels, since \(U^tP_L=TP_R=0\).
The first three columns on each side are orthonormal and
orthogonal to the remaining ones, whose Gram matrices dominate
the identity. Thus \eqref{e:exact18} and Section~\ref{s:small}
show that the four bounded input singular values tend to
\(1,1,1\) and a value at most \(\|j_*\|<1\).
Dividing \(A,B\) by \(s_6(D)\) preserves the limiting output
for fixed \(\eps,c\).

The elimination of the high coordinates is identical to
\eqref{e:pencil}, now with five high coordinates. Use
\(I_L=[M,N],\ I_R=[H,K],\ E_L=[E,a],\ E_R=[V,B']\)
and compress to the five individual columns from \(I_L,I_R\)
and the three paired columns \(\binom{E_L}{E_R}\).
Put
\[
 K_0=\diag(L_L,r,L_R,r),\qquad
 M_0=K_0^{-1}\binom{I_L^t D_0E_R}{I_R^t D_0^t E_L}.
\]
Here \(I_L^tD_0I_R=O(1)\) and \(U^t E_L=TE_R=0\), so the
first block is \(K_0^2/(h_0t^2)+O(1)\) and the off-diagonal
block is \(K_0 M_0+O(c^2\eps^2)\). The final Schur complement is
\begin{equation}\label{e:jumpout}
 2I_3-h_0(E_L^t\calR_A E_L+E_R^t\calR_B E_R)
                -t^2(M_0^t M_0+o(1)).
\end{equation}
The estimate in Section~\ref{s:five} applies since
\(\|M_0\|=O(\eps^{-1})\).

Set \(V_R'=V_R-2C_R+2n(J_R-j_R)j_R^t\) and
\(V_L'=V_L+2C_L+2\nu(J_L-j_L)j_L\).
The entries in \eqref{e:approx18} yield
\begin{equation}\label{e:jumpM}
 M_0=
 \begin{pmatrix}
 \eps m_G^t S/l & u/\eps+\eps V_L'\\
 W^t S/r & \nu J_L/r\\
 -uI_2/\eps-\eps V_R' & -\eps(u b_0+p m_h/l)\\
 -nJ_R^t/r & -p\omega/r
 \end{pmatrix}+O(\eps^2).
\end{equation}
The leading block in the product \(M_0^tM_0\) is
\(\eta\eps^{-2} I_3\), with no order \(\eps^{-1}\) term.
The first and second moments of the paired columns satisfy
\begin{align*}
 E_L^t A_0 E_L+E_R^t B_0 E_R
 &=\eta\eps I_3+\eps^3\begin{pmatrix}\alpha&C_A+C_B\\
                           (C_A+C_B)^t&F\end{pmatrix},\\
 E_L^t A_0^2 E_L+E_R^t B_0^2 E_R&=2I_3+o(1).
\end{align*}
Using \(2\lambda=3\eta\), division of \eqref{e:jumpout} by
\(2t^2\) gives
\[
 \mathcal O-(\Gamma-3)I_3+o(1),\qquad
 \mathcal O=\begin{pmatrix}g_R&-\chi\\-\chi^t&g_L\end{pmatrix},
\]
uniformly in \(c\). Direct multiplication gives
\begin{align*}
 g_R&=-\alpha-4I_2-u\operatorname{sym}(V_R')
          -\frac{n^2 J_R J_R^t+SWW^t S}{2r^2},\\
 g_L&=-F-4-uV_L'-\frac{\nu^2 J_L^2+p^2\omega^2}{2r^2},\\
 \chi&=C_A+C_B+\frac u2(Sm_G/l+u b_0+p m_h/l)
                  +\frac{\nu J_L S W+n p\omega J_R}{2r^2}.
\end{align*}

\subsection{A strict algebraic lower bound}
Put \(\gamma_2=\lambda_{\min}(\mathcal O)\).
The following integers enclose the entries after multiplication
by \(10^{14}\). To reproduce them, express each entry as a
quotient of polynomials in \(u\) over \(\mathbb Q\). Bound
each monomial by its endpoint values using the bracket
\(u_-<u<u_+\) in Appendix~\ref{s:checks}, check that each
denominator interval avoids zero and take the interval quotient.
\[
 \begin{array}{crr@{\qquad}crr}
 \toprule
 ij&\text{Lower}&\text{Upper}&ij&\text{Lower}&\text{Upper}\\
 \midrule
 11&46492997395185&46492997395186&12&-615033&-615032\\
 22&46492996427944&46492996427945&13&-2882716&-2882715\\
 33&46492953086999&46492953087000&23&7957308&7957309\\
 \bottomrule
 \end{array}
\]
In particular \(\mathcal O-0.4649294 I_3\) is strictly diagonally
dominant with positive diagonal. More precisely,
\begin{equation}\label{e:gamma2}
 0.46492951509<\gamma_2<0.46492951510 .
\end{equation}
For \(10^{14}\mathcal O-46492951509000 I_3\) the first,
second and third leading minors exceed \(4.58\cdot10^7\),
\(2.06\cdot10^{15}\) and \(1.39\cdot10^{18}\), respectively.
With \(46492951510000\) in place of the shift, the determinant
is below \(-7.38\cdot10^{17}\). These bounds follow by
taking each of the nine entries independently at both endpoints.
Every minor is affine in each entry separately, so the \(512\)
corners suffice. The positive definiteness test and the negative
determinant prove \eqref{e:gamma2}.

Fix \(\Gamma<3+\gamma_2\). For all sufficiently small \(\eps\),
uniformly for \(0<c\le1\), the limiting compression has eight
positive directions. Choose a finite \(N_0\) for each \(\eps,c\).
The normalized block then has five input values above one,
\(s_6(D)=1\), and \(s_8(Y_z)>h_0\).
Write \(m=3j+r_0,\ 0\le r_0<3\). Use \(j\) such blocks and
\(r_0\) of the three-dimensional blocks from
Section~\ref{s:padding}. The number of inputs above one is
\(k_0=5j+2r_0=\lceil5m/3\rceil\), and at least
\(8j+3r_0=k_0+m\) outputs exceed \(h_0\).
Add \(k-k_0\) large scalar triples when necessary. The choice
of the small-scale cutoff is independent of the copy counts.
This proves the last lower bound of Theorem~\ref{t:main}.

\appendix
\section{Exact arithmetic and two finite tests}\label{s:checks}
\subsection{Algebraic checks}
The supplementary programs use exact arithmetic.
The following list specifies the calculations needed for the
proof and separates them from the finite examples.

\begin{itemize}
\item \texttt{root.py} evaluates the integer system in
Section~\ref{s:root}, the inverse norm and Newton step, and the
monomial bound for its derivatives. Independently,
\texttt{jets.py} propagates value, gradient and Hessian intervals
through the factored polynomial on the full box. It evaluates
\(\|I-J_0^{-1}F_0'(\mathrm{box})\|_\infty<10^{-30}\) directly.
It also encloses the bound in Section~\ref{s:indices} using
the integer square root of \(\lfloor10^{70}\mu\rfloor\).
\item \texttt{box.py} uses rational intervals, rounded outwards
at \(10^{-55}\), for the algebraic parameters and the recovery
formulas in Section~\ref{s:match}. The determinant, gaps and
scaling derivative are checked symbolically in \texttt{dual.py}.
\item \texttt{witness.py} checks the small determinant after
reduction by \(u^3=2\). The six-dimensional construction uses
\texttt{matrices.py} for \eqref{e:input}, the Schur complements
and \eqref{e:M}. The script \texttt{bridge.py} checks
\eqref{e:lowercoeff}, the square completions,
\eqref{e:envelope} and the final two derivatives.
\item \texttt{crosscheck.py} checks the scalar coefficients of
the four completions in Lemma~\ref{l:master}, the spectral
matrix in \eqref{e:square}, the first choice of parameters
and the odd block in Section~\ref{s:padding}.
\item \texttt{identities.py} and \texttt{certificate.py} verify
\eqref{e:third} by the quartic calculation. For a separate
check, \texttt{bernstein.py} substitutes \(y=\tau x/(1-x)\) in
the difference of its two sides and uses congruence with
\(\diag(1-x,1)\). The determinant is a polynomial of degree
at most six. Its degree-six Bernstein coefficients on the
eight equal subintervals of \([0,1]\) are all greater than
\(0.063\), by interval arithmetic. Bernstein basis functions
are nonnegative and sum to one.
\end{itemize}

In detail, if \(D(x)=\sum_{i=0}^6 d_i x^i\) is this last
determinant, its Bernstein coefficient of index \(k\) on
\([j/8,(j+1)/8]\) is
\[
 b_{jk}=\sum_{r=0}^k\frac{\binom{k}{r}}{\binom{6}{r}}
            \sum_{i=r}^6 d_i\binom{i}{r}\frac{j^{\,i-r}}{8^i}.
\]
Lower bounds for \(10^6\min_k b_{jk}\), in order from
\(j=0\) to \(7\), are
\[
 1850912,\quad533954,\quad233185,\quad63851,\quad150453,\quad
 2276395,\quad11390434,\quad35060779.
\]

\subsection{The rectangular family}
The script \texttt{jump\_limit.py} bounds the entries of \(G,L\)
and \(\mathcal O\) in Section~\ref{s:jump}.
The script \texttt{jump\_minors.py} uses their integer enclosures
to verify \eqref{e:gamma2}.
For \texttt{jump\_expansion.py}, all low blocks are the Laurent
polynomials of \eqref{e:approx18} together with the fixed entries.
It checks \eqref{e:jumpgram}, both limits in
\eqref{e:jumpSchur}, the moment identities and the three
coefficients of \(M_0^tM_0\) at orders \(-2,-1,0\).
It reduces each rational identity in \(u\) by \(u^3-2\) after
clearing denominators. The additional \texttt{jump\_system.py}
forms each of the eighteen perturbation columns by placing a
symmetric unit variation in the indicated position. It checks
invertibility at zero, all eighteen residuals in
\eqref{e:exact18} at orders \(-1\) through \(2\), and every
entry of \eqref{e:jumpM} through order one.

\subsection{The fifth singular value}
For a finite positive-real example set \(\eps=10^{-16}\),
\(t=10^{-48}\) and \(N=10^{164}\).
The program \texttt{finite.py} specifies rational parameter
approximations for the six-dimensional block with
\(\delta=10^{-12}\), \(\kappa_0=10^{14}\). It uses
\[
 u_-=1.25992104989487316476721060727822835057025146470150,\quad
 u_+=u_-+10^{-50},
\]
where \(u_-^3<2<u_+^3\). Build the matrices in
Section~\ref{s:six} with \(u_-\) in place of \(u\) and
\(\eta=u_-^2,\ \rho=2u_-\). The entries in the three numerical
columns below are the indicated parameters multiplied by \(10^{14}\).
\[
 \begin{array}{lr@{\qquad}lr@{\qquad}lr}
 \toprule
 s&92964546418862&d&26053724389563&p&70710678118649\\
 n&807898891548081&\tau_0&56503261466386&\omega&72666939148824\\
 b&234604344426519&R&-5059675955074&y&-76619749572495\\
 \widehat b&2211468272338&x_0&3127546132332&z_0&2907509075963\\
 c_2&-3004967046934&j_0&847940372036&\sigma&-749309593827\\
 \bottomrule
 \end{array}
\]

Scale the sixth left and third right basis vectors by \(\sqrt2\).
The matrix entries become rational in these coordinates, with
Gram matrices \(H_L=\diag(1,1,1,1,1,2)\),
\(H_R=\diag(1,1,2,1,1,1)\). All 189 nonempty principal minors
of \(H_LA,H_RB,H_R-X^*H_L X\) are positive. With
\(w_*=1+10^{-120}\) and
\(h(b)=1-(3/u_+)\eps^4+b\eps^6\), the strict counts before
normalization are
\[
\begin{array}{lcc}
 \toprule
 \text{Matrix}&\text{Threshold}&\text{Number above}\\ \midrule
 D&1/w_*&5\\
 D&w_*&3\\
 Y_t&w_*h(3.455943225312)&5\\
 Y_t&w_*h(3.455943225313)&4\\
 Y_t&w_*h(3.455943225314)&3\\ \bottomrule
\end{array}
\]
One calculation uses symmetric elimination on
\(F^*H_LF-\beta^2 H_R\) for \(F=D,Y_t\).
For a second calculation \texttt{pencils.py} uses the same
matrix entries and counts positive roots of the characteristic
polynomial of
\[
 \begin{pmatrix}
 -\beta H_L(I+t'A)^2&H_LD\\
 D^*H_L&-\beta H_R(I+t'B)^2
 \end{pmatrix},
 \qquad t'=0\ \text{or}\ t .
\]
Congruence gives the desired count at \(\beta\). All roots are
real and nonzero. Descartes' rule is exact here, since the
variations for a polynomial and its reflection sum to at most
its degree and account for all roots.

Thus \(d_*=s_4(D)\) lies strictly between \(1/w_*\) and \(w_*\).
Dividing \(A,B\) by \(d_*\) gives output \(Y_{t/d_*}/d_*\).
Since \((1+tx)/(1+tx/d_*)\ge\min(1,d_*)\) for \(x\ge0\),
its fifth singular value is at least
\(\min(d_*,1/d_*)s_5(Y_t)>h(3.455943225312)\).
This one-sided bound tests a fixed scale. The uniform asymptotic
lower bound uses the family in Sections~\ref{s:six}--\ref{s:padding}.

\subsection{The eighth singular value}
Use the data of Section~\ref{s:jump} with
\(\eps=10^{-13},\ t=10^{-39},\ N_0=10^{138}\), again
substituting \(u_-\) for \(u\) in the matrices, without
identifying its cube with two. Solve \eqref{e:exact18} exactly.
For rational coordinates scale the ninth left basis vector
and the fifth and sixth right basis vectors by \(\sqrt2\).
With the resulting Gram matrices \(H_L,H_R\), all three
positivity tests above are strict. Set \(w_*=1+10^{-100}\)
and use \(h(b)\) above with the new value of \(\eps\).
The input counts at \(1/w_*,w_*\) are eight and five.
The output counts at \(w_*h(b)\), before normalization, are
\[
 \begin{array}{rcrcrc}
 \toprule
 b&\text{Count}&b&\text{Count}&b&\text{Count}\\\midrule
 3.4649294&8&3.46492951509&8&3.46492951510&7\\
 3.4649297&7&3.46492997&6&3.46493005&5\\
 \bottomrule
 \end{array}
\]
The script \texttt{jump\_finite.py} uses fraction-free
elimination on the dilation for both input thresholds and
the four output thresholds with at most eight decimal places.
The program \texttt{jump\_schur.py} checks all the counts by
characteristic polynomials after eliminating the left block.
It uses
\[
 K=(I+t'A)^{-1}D,\qquad
 K^*H_L K-\beta^2(I+t'B)^*H_R(I+t'B),
\]
with \(t'=0,t\) as appropriate. The same normalization argument
as above, now dividing by \(s_6(D)\), gives a strict lower bound
\(h(3.46492951509)\) on the eighth output. The counts at higher
thresholds concern the unscaled matrices.

\subsection*{Verification files}
The file \texttt{anc/README.txt} gives instructions for reproducing the
nineteen calculations in this appendix. The additional script
\texttt{anc/opening.py} checks the ranks, indices, thresholds and gap
in the opening comparison using the bounds of Theorem~\ref{t:main}.
Its output appears in \texttt{anc/opening.txt}.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He approved the opening comparison of three rank budgets, the updated reference to the companion paper and the inclusion of the verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, comparison with prior work, verification code and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}